%% file: quotientlaw.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prime counts in a fixed residue class and the factorization of the quotient},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\e}{\mathrm e}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\st}{\mathop{\sum}\nolimits^{*}}
\newcommand{\BP}{\mathcal P}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\lplus}{\log^+}
\newcommand{\exc}{\mathrm{exc}}
\newcommand{\typ}{\mathrm{typ}}
\newcommand{\vt}{\mathcal I}
\newcommand{\Mp}{M_{+}}
\newcommand{\Mm}{M_{-}}
\newcommand{\bd}{\boldsymbol}
\newcommand{\cA}{\mathcal A}
\newcommand{\sq}{\sqrt X}

\newcommand{\Sa}{\mathfrak S_a}
\newcommand{\Rec}{\mathcal R}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Prime counts in a fixed residue class\\[3pt]
and the factorization of the quotient\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $a$ be a fixed nonzero integer. How large can $Q$ be if
the sum over $q\le Q$, $(q,a)=1$, of the absolute errors
in counting primes in the class of $a$ is to be $o(\pi(X))$?
For each fixed $\eta>0$ we obtain
\[
             Q=\sqrt X\exp((\log X)^{9/10-\eta}),
\]
with a maximum over the counting endpoint inside the sum.
We combine a comparison by two weights with a sieve
on the quotient $(P-a)/q$ of a prime $P$ in the progression.

On a single interval $Q<q\le 2Q$ the relative error tends to
zero in every fixed positive moment as soon as
$\log(X/Q)/\log\log X\to\infty$. This holds also for prime
moduli. For almost all moduli we give a simultaneous
asymptotic formula in intervals of length $y/(\log y)^D$
from $y=q\exp((\log\log q)^{2+\eta})$ onwards. A lower
bound by any prescribed fraction of the expected count
starts at $q(\log q)^C$. We also estimate the joint law of
small prime factors of the quotient. In a coupling with
independent exponents we can retain the complete list
up to $\exp((\log X)^{9/10-\eta})$ apart from a bounded
number of substitutions, with a bound on the sum of
the failure probabilities weighted by $1/\varphi(q)$.
For the full quotient we hide one prime in each of a
bounded number of ranges and compare with a weighted
model on integers. We calculate the leading error caused
by revealing the entire quotient in exceptional cases.
We also obtain the joint law of the Liouville and M\"obius
values and the small prime exponents in the short
intervals above.

The proofs use Hughes's recent estimate for a prescribed
product of prime factors in a shift. The cumulative bound
also uses Huixi Li's estimate for Kloosterman sums at
ratios and earlier work on a cubic mean bound. These
inputs are preprints.
\end{abstract}
\tableofcontents
\clearpage
\input{results}
\input{law}
\input{selection}
\input{comparison}
\input{model}
\input{exceptions}
\input{moments}
\input{windows}
\input{whole}
\input{parity}
\input{weights}
\input{transfer}
\input{signs}
\input{references}
\end{document}

%% file: results.tex
\section{Two ranges for the modulus}\label{sec:results}

A progression may contain the expected number of primes to
within a small relative error, and the sum of those errors
over many scales may still be large. For example, an error
of one per cent of the main term on the moduli between
$Q$ and $2Q$ costs roughly one per cent of the number of
primes, whether $Q$ is near $\sqrt X$ or near $X^{9/10}$.
Between the two scales there are of order $\log X$ such
intervals. We first give a bound for the sum over all the
scales up to a point beyond $\sqrt X$. We then consider
what can be proved on a single scale even as the length of
the progression approaches a power of $\log X$.

Fix an integer $a\ne0$. Let $\pi(I)$ count the primes in
an interval $I$ and $\pi(I;q,a)$ those congruent to $a$
modulo $q$. We write $y$ for $(0,y]$ in either count.
Put
\[
 L=\log X,\quad \ell=\log L,\quad
 d_q(y)=\pi(y;q,a)-\frac{\pi(y)}{\ph(q)},\qquad
 D_q(X)=\frac{\ph(q)}{\pi(X)}\sup_{0\le y\le X}|d_q(y)|.
\]
We take $X$ sufficiently large. Write $q\sim Q$ for
$Q<q\le2Q$ and use a star to require $(q,a)=1$.

\begin{thm}\label{th:sum}
For every $\eps>0$, uniformly for $0\le V\le 0.0001 L$,
\begin{equation}\label{eq:sum}
  \st_{q\le\sq\exp V}\sup_{0\le y\le X}|d_q(y)|
  \ll_{a,\eps}\pi(X)L^\eps\,
       \frac{(V+\ell)^4}{L^4}
             \left(1+\frac{V+\ell}{\sqrt L}\right).
\end{equation}
In particular the sum is $o(\pi(X))$ for
$V\le L^{9/10-\eta}$ with any fixed $\eta>0$.
\end{thm}

For $V=L^{4/5}$ the ratio to $\pi(X)$ is
$O_{a,\eps}(L^{-1/2+\eps})$. For $V=cL$ with fixed
$0<c\le0.0001$ the bound falls short of a saving. The exponent
$9/10$ concerns the logarithm of the extra factor in the
range of moduli. Elliott--Halberstam \cite{EH} would give
every fixed logarithmic saving up to $X^{1-\eta}$, with
a maximum over reduced classes as well. All our estimates
keep $a$ fixed.

\begin{thm}\label{th:one}
Let $s\ge1$ be fixed and suppose
\begin{equation}\label{eq:short}
                   \frac{\log(X/Q)}{\log\log X}\longrightarrow\infty,
                   \qquad 1\le Q\le X .
\end{equation}
Then
\[
     \st_{q\sim Q}\frac{D_q(X)^s}{\ph(q)}=o(1),\qquad
     \st_{\substack{q\sim Q\\q\ \mathrm{prime}}}
                       \frac{\log(2Q)}{\ph(q)}D_q(X)^s=o(1).
\]
\end{thm}

These measures have bounded mass, so the conclusions extend
to $0<s<1$ by H\"older. The first estimate also holds
with the ordinary average $Q^{-1}\sum_{q\sim Q}^*$.
For example $X/Q=\exp(\ell\log\ell)$ suffices. Theorem
\ref{th:one} and the next theorem are independent of
the estimates near $\sqrt X$ used for Theorem~\ref{th:sum}.

\begin{thm}\label{th:windows}
Fix $A,D>0$ and let $Q\to\infty$. For a modulus $q$ consider both $I=(0,y]$
and
\[
          I=(y,y+\Delta],\qquad y(\log y)^{-D}\le\Delta\le y .
\]
\begin{enumerate}
\item For every $0<\eps<1$ there is $C>0$ such that
for all but $O(Q(\log Q)^{-A})$ moduli $q\sim Q$
coprime to $a$,
\begin{equation}\label{eq:lowerwin}
       \pi(I;q,a)\ge(1-\eps)\frac{\pi(I)}{\ph(q)}
          \qquad\text{for all such $I$ with }y\ge q(\log q)^C.
\end{equation}
\item For every $\eta>0$, for all but $O(Q(\log Q)^{-A})$
moduli $q\sim Q$ coprime to $a$,
\begin{equation}\label{eq:twowin}
   \pi(I;q,a)=\frac{\pi(I)}{\ph(q)}
       \big(1+O((\log\log q)^{-\eta/2})\big)
\end{equation}
for all such $I$ with
$y\ge q\exp((\log\log q)^{2+\eta})$.
\end{enumerate}
The constants may depend on $a,A,D$ and on $\eps$ or
$\eta$, respectively.
\end{thm}

In each assertion the exceptional set is common to all
the indicated intervals. For instance, for a modulus outside
the first set and a prime $P\equiv a\bmod q$ beyond the
threshold, the next prime in the progression is within
$P/(\log P)^D$ of $P$. The constant $C$ depends on the
fraction requested in \eqref{eq:lowerwin}. The estimates
are ineffective.

\subsect{Why the quotient occurs}
Write $P=a+qm$. If $m$ has enough prime factors in
suitable ranges, a recent theorem of Hughes
\cite[Theorem 36]{Hughes} lets us replace the prime
weight on $P$ by a sieve weight. The test on the remaining
cofactor can depend on $q$ through a sum over its divisors.
This use of the cofactor for individual residue classes
is due to Karalis and Cleveland \cite{KC} and also occurs
in Bansemer and Breyer \cite{BB}. We use four interlaced
families of prime intervals to apply Hughes's theorem and
keep the full length available for the sieve on $m$.

For Theorem~\ref{th:one} we can afford to count the
remaining quotients by an upper bound sieve. For large
$Q$, the sieve needs a long variable. For example, the
second factorial moment asks for primes $m_1q+a$ and
$m_2q+a$ with $m_1\ne m_2$. We sieve the variable $q$.
The cost at primes dividing $m_1m_2(m_1-m_2)$ must be
averaged over the restricted set of quotients. A uniform
upper bound on this cost would introduce an unbounded
factor at the short end of \eqref{eq:short}. For
Theorem~\ref{th:windows}(2) we use a different estimate
that makes the dependence on the order of the moment
explicit.

For Theorem~\ref{th:sum} we need a much smaller cost on
the remaining quotients. Let $v=\lplus(Q/\sqrt X)$
where $\lplus u=\max(0,\log u)$, and consider for the
moment $v=L^{4/5}$. On one dyadic interval of moduli,
the moduli on which we need a correction to the prime
indicator have mass $O(v/L)$ under $1/\ph(q)$. The
upper correction in the earlier cubic estimate \cite{Profiles}
has relative mass $O((v/L)^2)$. In Section~\ref{sec:weights}
we reduce this mass to $O((v/L)^3)$ using Huixi Li's
new estimate for Kloosterman sums at ratios. That step
also gives a criterion for the distribution of primes
in terms of two types of products of three primes
(Proposition~\ref{prop:triples}). We then impose the
condition on the quotient \emph{on the correction itself}
in the reference measure. This multiplies the cost by
$O_\eps(L^{-1/2+\eps})$. The resulting exponent per
dyadic interval is $-4/5-1/2=-13/10$, up to $\eps$.
Summing $O(L^{4/5})$ such bounds gives the exponent
$-1/2$ above. The sign of the correction will be needed
only for the last comparison.

\subsect{Earlier results and inputs}
For moduli near the square root see the results of
Bombieri, Friedlander and Iwaniec \cite{BFII,BFIII} and Maynard
\cite[Theorems A and 1.1]{MayI}. The last paragraph on p.~4 of that preprint also
suggests a fourth power in place of the second power
of the excess exponent in Theorem A. The distinction
between weights with a strong distribution estimate and
bounds for the primes for almost all moduli also occurs
in Runbo Li \cite[Theorems 2.1 and 2.2]{LiH}. For the prime
count at $X$, the previous estimate
\cite[Theorem 1.1 and Corollary 1.2]{Profiles}
gives $O_a(\pi(X)(V+\ell)^4/L^3)$ for the sum in
\eqref{eq:sum} without the supremum. This gives
$o(\pi(X))$ for $V=o(L^{3/4})$. We specify in
Section~\ref{sec:weights} the parts of its proof that
we use. A smaller leading constant in the cubic bound
for fixed excess exponent is given in
\cite[Theorem 2.1]{Levels}.

The corresponding fourth power for an ordinary count
at one endpoint follows without the estimates on the
quotient. Write $w=(\lplus(Q/\sq)+\ell)/L$.

\begin{thm}\label{th:quartic}
For $1\le Q\le X^{0.5001}$ and $s\ge1$ fixed we have,
with $d_q^+(X)=\max(d_q(X),0)$,
\begin{equation}\label{eq:quartic}
 \begin{aligned}
  \st_{q\sim Q}\frac1{\ph(q)}
      \left(\frac{\ph(q)|d_q(X)|}{\pi(X)}\right)^s
          &\ll_{a,s} w^{2s+2},\\
  \st_{q\sim Q}\frac1{\ph(q)}
      \left(\frac{\ph(q)d_q^+(X)}{\pi(X)}\right)^s
          &\ll_{a,s} w^{3s+1}.
 \end{aligned}
\end{equation}
In particular $\sum_{q\sim Q}^* |d_q(X)|\ll_a \pi(X) w^4$.
\end{thm}

For a fixed class, Karalis and Cleveland
\cite[Theorems 1.1 and 2.5]{KC} obtain an error
$O(\pi(X)L^{-1/2+\eps})$ on each dyadic interval of
moduli $Q\le X^{1-\eps}$. For a fixed positive excess exponent
this gives a saving in $\log X$ that a bound by $w^4$ alone
does not give. The strength of \eqref{eq:quartic} lies
in its uniformity as the excess exponent decreases.
Summing \eqref{eq:quartic} for $s=1$, and using
Bombieri--Vinogradov up to $\sq L^{-C}$ with $C$ large,
gives $o(\pi(X))$ at the common endpoint for
$V=o(L^{4/5})$. This uses no selection of factors of the
quotient.

The proof of Karalis and Cleveland uses a bilinear
estimate for a fixed shift from a companion preprint
\cite[Section 2 and Proposition 6.1]{KCmarks}, where
the marks can already start at a power of $\log X$.
Bansemer and Breyer \cite[Theorem 1.12]{BB} give a
simultaneous asymptotic formula from
$y=q\exp((\log q)^\beta)$ for fixed $0<\beta\le1/2$
under their bilinear hypothesis $\mathrm{T1}(a)$.
Their Theorem 1.15 includes the maximum over the
endpoint and a bound for prime moduli. Its estimate
summed up to $X\exp(-\sqrt L)$ is $O(X L^{-1/2+\eps})$,
which need not be small compared with $\pi(X)$.
Their companion paper \cite[Theorem 1.1 and Corollary 2.10]{BBmore}
treats short intervals and a mean square estimate. In their short intervals the relative error is $O((\log q)^{-\beta+\eps})$ outside
$O(Q(\log Q)^{-A})$ exceptions. Their moment argument
\cite[Section 4.5]{BB} and subdivision into intervals
\cite[Section 2.1]{BBmore} are especially relevant to
our proofs. We retain the local factors in the moment
estimate and also give a bound for growing orders.
The new starting points in Theorem~\ref{th:windows}
use the option of beginning the prime intervals at a
power of $\log X$ in Hughes's theorem.

Hughes \cite[Corollary 37]{Hughes} already obtains at least
$(\log q)^{C^\sharp-3}$ primes in $(q,q(\log q)^{C^\sharp}]$
in the fixed class for almost all moduli, with his own
constant $C^\sharp$. Theorem~\ref{th:windows}(1) asks
for a prescribed fraction of the predicted count.
For each fixed $N>2$, Friedlander and Granville
\cite[pp.~20--21]{FG} give deviations of fixed relative
size in both directions at $y=q(\log q)^N$ for at least
$Q^{1-1/\log\log Q}$ moduli in a dyadic interval, for
each fixed nonzero class. This lower bound is smaller
than $Q(\log Q)^{-A}$ for each fixed $A$ when $Q$ is
large. See also Hughes \cite[Remark 38]{Hughes}.

The method of selecting prime factors in a shift
goes back in particular to the work of OpenAI
\cite[Sections 3--7]{OpenAIPredecessors} on the
Poisson--Dirichlet law for the factors of $P-1$.
Our proofs rely directly on Hughes's Theorem 36 and,
for the cumulative estimate, on the arguments of
\cite{Profiles} and Huixi Li's estimate \cite[Theorem 1.1]{Huixi}.
These are recent preprints. Theorem
36 itself is a strong result about primes with a
prescribed family of factors in a shift. We do not
assume the bilinear hypothesis of \cite{BB}.

%% file: law.tex
\section{What can be seen of the quotient?}\label{sec:law}

Suppose that $P$ is prime, $P>a$ and $P\equiv a\bmod q$.
To test divisibility of $m=(P-a)/q$ by an integer $d$,
we need the class of $a$ modulo $qd$. Thus the local
model for this test should give probability
$\ph(q)/\ph(qd)$ if $(d,a)=1$. This prescription is
consistent even at primes dividing $q$.

\subsect{The model}
Take $1\le Z\le X$. At the primes $p\le Z$, $p\nmid a$,
let $Y_{q,p}$ be independent nonnegative integer random
variables with
\begin{equation}\label{eq:local}
  \PP(Y_{q,p}\ge j)=\frac{\ph(q)}{\ph(qp^j)}
      =\begin{cases}
           p^{-j} & p\mid q,\\
           p^{1-j}/(p-1) & p\nmid q
        \end{cases}
        \qquad(j\ge1).
\end{equation}
For $a=1$ and $q$ odd, $Y_{q,2}\ge1$ with probability
one. Indeed for every odd prime $P$ in this progression
the quotient is even. For $q$ even we get probability
$1/2$. Replacing $q$ by its squarefree part in the
divisibility test on $P-1$ could change the observation.
For example at $q=4$, $P=13$, the quotient has valuation
zero at $2$, whereas $(P-1)/2$ has valuation one.

Separate the primes $p\le Z$, $p\nmid a$, into a set $E$
and disjoint sets $R_1,\ldots,R_m$ covering the remainder,
where $m\le\exp(\sqrt\ell)$. For a positive integer $u$ put
\[
 \OO(u)=\left((v_p(u))_{p\in E},\
         \left(\sum_{p\in R_i}\ind_{p\mid u},
               \sum_{p\in R_i}v_p(u)\right)_{1\le i\le m}\right).
\]
Here $v_p$ denotes the exponent of $p$.
Write $\mu_q$ for the law obtained by using $Y_{q,p}$
in place of $v_p(u)$, with $\ind_{Y_{q,p}\ge1}$ for
$\ind_{p\mid u}$. The sets may depend on $X,Q$ and are
common to the moduli. Any coordinates may be discarded.
Taking $Z=1$ gives the ordinary count. With $E$ empty and a single group, the observation gives
the two small prime factor counts, with and without
multiplicity. We use $m$ for the number of groups only
in this definition.

Ford \cite[Theorem 1]{FShift} studies the joint law of
the valuations for shifted primes without conditioning
on a progression, under a distribution hypothesis that
holds with parameter $1/2$ by Bombieri--Vinogradov. For a general sieve formulation see
Gorodetsky \cite{Goro}. Bansemer and Breyer
\cite[Theorem 9.8 and Remark 9.10]{BB} compare a factorization with
grouped prime factors in one range and with individual
factors outside it to a weighted model, under a bilinear
hypothesis. Their observation can include the largest
prime factors. We will condition on the modulus and retain
the sum of absolute errors over the observations.
Section~\ref{sec:whole} gives a comparison that includes
the largest prime factors as well.

\subsect{Position of the prime}
For a counting interval $I\subseteq(0,X]$, define a signed
measure on the countable set of possible observations by
\begin{equation}\label{eq:measure}
 e_q(I)=
    \sum_{\substack{P\in I,\ P\ \mathrm{prime}\\P\equiv a\bmod q}}
         \delta_{\OO((P-a)/q)}
          -\frac{\pi(I)}{\ph(q)}\mu_q .
\end{equation}
Assign the zero vector to all $P\le a$ in this sum.
For a real signed measure $e$ write
$\|e\|_1=\sum_u|e(\{u\})|$ and
$\|e\|_+=\sum_u\max(0,e(\{u\}))$.
There is no factor $1/2$ in either definition.
The positive part is subadditive and need not be
symmetric under a change of sign.
Set
\begin{equation}\label{eq:T}
 T_q=\frac{\ph(q)}{\pi(X)}
    \sup_{\vt}\left(\sum_{I\in\vt}\|e_q(I)\|_1^r\right)^{1/r}.
\end{equation}
For $r>1$ fixed the supremum is over all finite
partitions of $(0,X]$ into intervals open on the left,
closed on the right. For $r=1$ take at most $L^H$
intervals, for any fixed $H>0$. Use $T_q^+$ for the
same expression with $\|\cdot\|_+$. Each modulus has
its own partition. In either version $D_q(X)\le T_q$.
For a variational theorem on primes with a sum over
residue classes see Lewko and Lewko \cite[Theorem 4]{LLBH}.

\subsect{A single scale}
The cost of observing individual prime factors depends
on how many potential divisors of the quotient this
removes from the proof. Put
\[
              H_E(u)=\prod_{\substack{p\in E\\\log p\le u}}
                           (1-1/p)^{-1}.
\]
It is at most $O(1+\min(u,\log Z))$ by Mertens' theorem.

\begin{thm}\label{th:far}
Fix $s\ge1$ and $0<\theta<1/2$, and use either convention
in \eqref{eq:T}. Put $M=X/Q$, $h=\log M$,
$b=\min(h,L^\theta)$ and $Y=b/\ell$.
There are positive constants $C_0,C_1,c$ such that
for $1\le Q\le XL^{-C_0}$,
\begin{equation}\label{eq:far}
 \left(\st_{q\sim Q}\frac{T_q^s}{\ph(q)}\right)^{1/s}
   \ll \min\left(1,\frac{(1+\log Y)^{C_1}}{Y}H_E(b)\right)
                   +\exp\left(-\frac{c h}{\log(2Z)}\right).
\end{equation}
The same holds with the measure
$\ind_{q\ {\rm prime}}\log(2Q)/\ph(q)$ on the left.
The constants can depend on $a,s,\theta$ and
the fixed parameters in \eqref{eq:T}.
\end{thm}

Taking $Z=1$ proves Theorem~\ref{th:one}. For
$h\ge L^\beta$ with fixed $0<\beta<1$, the first term in
\eqref{eq:far} is $O_\eps(L^\eps H_E(\sqrt L)/\min(h,\sqrt L))$
if $\theta$ is sufficiently close to $1/2$. For instance,
when $Q\le X^{1-\beta}$ and $\log Z\le L^\alpha$ with
$0\le\alpha<1/2$, we can keep all the valuations with a
bound $O_{\eps,\beta,\alpha}(L^{-1/2+\alpha+\eps})$.
This bound applies to the norm on the left, so Markov's
inequality with a larger fixed $s$ gives the same order,
with any prescribed $\eps>0$, outside $O_A(QL^{-A})$
moduli. Here $\ph(q)\le2Q$ suffices for the conversion
to a count of exceptions.

\subsect{The gain near the square root}
We give a second estimate using the same model.
The two scales $b$ below and in Theorem~\ref{th:far}
play different roles.

\begin{thm}\label{th:near}
Fix $0<\gamma<1$, $s\ge1$ and $\eps>0$, and suppose
\[
         1\le Q\le X^{0.5001},\qquad \log Z\le L^{1-\gamma}.
\]
Put
\begin{equation}\label{eq:nearpar}
 \begin{split}
 v&=\lplus(Q/\sq),\quad t=v+(1+\log Z)\ell,\quad w_0=t/L,\\
 b&=\min(t,\sqrt L),\qquad R=\min(1,H_E(b)/b).
 \end{split}
\end{equation}
Then
\begin{equation}\label{eq:near}
 \st_{q\sim Q}\frac{T_q^s}{\ph(q)}
        \ll L^\eps w_0^{2s+2} R^s,\qquad
 \st_{q\sim Q}\frac{(T_q^+)^s}{\ph(q)}
        \ll L^\eps w_0^{3s+1} R^s .
\end{equation}
The constants may depend on $a,s,\gamma,\eps$ and
the fixed parameters in \eqref{eq:T}.
\end{thm}

\begin{cor}\label{cor:total}
In the notation of Theorem~\ref{th:near} let
$0\le V\le0.0001L$ and $T=V+(1+\log Z)\ell$.
For common observations at all scales we have
\begin{equation}\label{eq:joint}
 \st_{q\le\sq\exp V}\frac{T_q}{\ph(q)}
    \ll L^\eps\frac{T^4}{L^4}
             \min\big(T,H_E(\sqrt L)(1+T/\sqrt L)\big).
\end{equation}
\end{cor}

This implies Theorem~\ref{th:sum}. With $E$ empty we may
take both $V$ and $\log Z$ up to $L^{9/10-\eta}$, for any
fixed $0<\eta<9/10$, and the right hand side tends to zero
for small enough $\eps$. If we ask for all valuations
separately, $\log Z\le L^\alpha$ with $0\le\alpha<1/2$
permits $V\le L^{9/10-\alpha/5-\eta}$. For
$1/2\le\alpha<4/5$ use the first term of the minimum
to take $V\le L^{4/5-\eta}$. In the two examples with
$\alpha$ take $\eta>0$ small enough that the exponent
allowed for $V$ exceeds $\alpha$. These examples follow
by substitution in \eqref{eq:joint}. In the next section
we give a finer observation in which only a bounded
number of prime factors need to lose their identity.

Sections~\ref{sec:select}--\ref{sec:model} give the common
part of the proofs. Sections~\ref{sec:exc}--\ref{sec:parity}
treat a single scale and the simultaneous estimates.
Sections~\ref{sec:weights}--\ref{sec:signs} give the
additional argument for summation near the square root.

%% file: selection.tex
\section{Choosing prime divisors of the quotient}\label{sec:select}

The theorem we use compares the von Mangoldt function
with the weight
\[
           \Lambda_z(n)=\prod_{p\le z}
                   \left(\frac{p}{p-1}\ind_{p\nmid n}\right)
                 \qquad(n\ge1).
\]
Its mean on ordinary integers is close to one. The
comparison is made after summing over a product of
primes, one from each of several specified intervals.
We call the primes available for this choice \emph{marks},
as in \cite{KC}.

\subsect{Input from Hughes}
Here is the second estimate of \cite[Theorem 12]{Hughes}
with the range of starting points of
\cite[Theorem 36]{Hughes}. We set the width parameter
$c$ of that paper equal to $2$. Fix
\[
  0<\theta<1/2,\qquad
  0<\kappa<\min(\theta,(1-2\theta)/3),\qquad A'>0.
\]
There are an integer $K\ge1$ and constants $B_*,C_*>0$
such that the following holds for large $x$. Put
$L_x=\log x$. For
$C_*\log L_x\le w_1\le L_x^\kappa$ form the list
$w_1,16 w_1,16^2w_1,\ldots$ up to $L_x^\theta/2$.
Choose any $K$ entries and let $\cA$ consist of the
products of one prime from each of the corresponding
intervals $(\exp w,\exp(2w)]$. For any complex weights
$|\xi(p)|\le1$, put $\xi(b)=\prod_{p\mid b}\xi(p)$
on $\cA$. Uniformly for
$L_x^{B_*}\le z\le\exp(L_x^{1-\kappa})$ one has
\begin{equation}\label{eq:hughes}
 \sum_{v\ge1}\left|
      \sum_{\substack{b\in\cA\\ x<bv+a\le2x}}
        \xi(b)(\Lambda-\Lambda_z)(bv+a)\right|
                           \ll x L_x^{-A'} .
\end{equation}
The shift in that theorem is $\nu=-a$. The starting
constant $C_*$ can be increased. We use the uniformity
in the entries and the freedom in $\xi$, as well as
the absolute value over $v$.

\subsect{A system common to several scales}
Fix $D_0>0$. We will apply \eqref{eq:hughes} for
$XL^{-D_0}\le x\le X$. Choose $z=L^B$ where
$B\ge\max(2,B_*)$ is fixed. For $1\le U\le L^\theta/2$
and $C_2\ge 2\max(1,C_*)$, put
\begin{equation}\label{eq:bands}
   \lambda_j=2^j C_2\ell,\qquad
   \BP_j=\{p\ \text{prime}:\exp\lambda_j<p\le
                        \exp(2\lambda_j),\ p\notin E\},
            \quad j\ge0,\quad 2\lambda_j\le U .
\end{equation}
The available primes exceed $|a|$ for large $X$.
Give each such prime its group index in the observation
or the index zero if $p>Z$. If we wish to sum over primes
of a specified index in an interval, the exclusions and
the index restriction can both be imposed through $\xi$.

A quotient $u$ \emph{hits} $j$ if some prime of $\BP_j$
divides $u$. Call $u$ typical if it hits at least $4K$
indices, and exceptional otherwise. With fewer than
$4K$ intervals everything is exceptional.
For a typical $u$ let $J$ be the set of its first $4K$
hits. Choose the smallest residue modulo $4$ containing
at least $K$ indices of $J$, and let $J^+$ consist of
the first $K$ indices of $J$ in that residue.
For this residue $i\in\{0,1,2,3\}$ use the starting
point $2^i C_2\ell$ in \eqref{eq:hughes}. It is between
$C_*\log L_x$ and $L_x^\kappa$ for all the indicated $x$
when $X$ is large. The selected entries belong to this
list, since $2^4=16$ and $2\lambda_j\le L^\theta/2
\le L_x^\theta$. The fixed $z$ is admissible throughout.
This choice lets us use consecutive intervals in
\eqref{eq:bands} when estimating the exceptional set.

\subsect{Keeping the unselected prime factors}
For each $j\in J^+$ let $p_j$ be the least prime of
$\BP_j$ dividing $u$. Delete one copy of each $p_j$ and
write $u'=u/\prod_{j\in J^+}p_j$. Define a new observation
$\OO^\sharp$ as follows.
\begin{itemize}
\item Keep $\OO(u)$ and the indicator of being typical.
For exceptional $u$ keep also every valuation at
$p\le Z$, $p\nmid a$.
\item For typical $u$ keep $J$, the group index of
each $p_j$ (possibly zero), and every valuation of
$u'$ at $p\le Z$, $p\nmid a$.
\end{itemize}
Use the same rule on the independent variables, extending
them up to $\max(Z,\exp U)$ to select the primes.
Bansemer and Breyer \cite[Remark 9.10]{BB} already
propose hiding the identities of the factors in a
bounded number of selected intervals while keeping
counts in them. Here we retain all but one occurrence
even in each such interval. The rule is deterministic.
If there are three distinct
prime factors of $u$ from one selected interval and
all three are at most $Z$, we retain the two larger ones
with their exponents, together with all but one copy
of the smallest. We keep $\OO(u)$ explicitly so as to
preserve both counts also on multiples of squares.
As before, primes $P\le a$ have a fixed dummy observation.

\begin{thm}\label{th:deletion}
In each of Theorems~\ref{th:far} and \ref{th:near}
and Corollary~\ref{cor:total}, there is a choice of the
parameters of \eqref{eq:bands} and of $K$, common to the
moduli in the estimate, such that the conclusion holds
also for $\OO^\sharp$ and its model. In particular $K$
is independent of $X,Q,Z,E$ and the group partition.
For each result there is a fixed $\xi_0>0$ for which
up to $L^{\xi_0}$ groups are allowed.
\end{thm}

For Theorem~\ref{th:far} take
$U=b/(C_6(1+\log Y))$ with a sufficiently large
constant $C_6$. For Theorem~\ref{th:near} take
$U=\min(t/\ell,L^\theta/2)$ and for
Corollary~\ref{cor:total} replace $t$ by $T$ in
this choice. Here $\theta$ in the last two results
will be taken sufficiently close to $1/2$. We prove
the three extensions together with their respective
statements. We record a consequence for the list up to
$Z$. For couplings measured by insertions and deletions
of factors of a uniform integer, see Arratia
\cite[Theorem 3]{Arratia}.

\begin{cor}\label{cor:coupling}
Fix $0<\eta<9/10$. Let $V,\log Z\le L^{9/10-\eta}$
be nonnegative. For $q\le\sq\exp V$, $(q,a)=1$,
choose a prime uniformly among the primes $P\le X$
in this class if there are any. Couple the list of
prime factors $\le Z$, $p\nmid a$, of $(P-a)/q$,
counted with multiplicities, with the list having
the independent exponents \eqref{eq:local}.
There are a fixed $K=K(a,\eta)$, parameters of the
observation common to the moduli and couplings for
each $q$ such that
\[
  \st_{q\le\sq\exp V}\frac1{\ph(q)}
       \PP(\text{failure at }q)=o(1).
\]
Success means that the two lists agree after at most
$K$ substitutions of one prime for another. Declare
failure if the class is empty or $P\le a$.
\end{cor}

\begin{proof}
Use the extended Corollary~\ref{cor:total} with $E$
empty and one group if there are primes to observe.
Write $m_q=\pi(X;q,a)\ph(q)/\pi(X)$. When $m_q>0$,
let $\alpha_q$ be the law of the actual observation,
$\mu_q^\sharp$ its model. Then
\[
   \|\alpha_q-\mu_q^\sharp\|_1
   \le |1-m_q|+\|m_q\alpha_q-\mu_q^\sharp\|_1
   \le 2 T_q
\]
using the extended $T_q$. Match the common mass at each
observation, then sample the original lists conditionally.
The chance of an unmatched observation is at most $T_q$.
For matched observations the retained lists agree and
the number of deletions within the window is the same,
since group zero is recorded. An empty class has
$T_q\ge1$. The extra probability for $P\le a$ is
$O_a(\ph(q)/\pi(X))$ if $m_q\ge1/2$, and is at most
$2T_q$ otherwise. Summation using \eqref{eq:joint}
proves the corollary.
\end{proof}

A test sensitive to the identity of even one prime
can distinguish two lists on a successful match.
Thus the bound on substitutions leaves open the size
of the total variation distance for the complete lists.

\subsect{What is left over}
If $J_0$ is the number of intervals in \eqref{eq:bands},
put
\begin{equation}\label{eq:rho}
    \rho=\min\left(1,(1+J_0)^{4K}
               \prod_{p\in\bigcup_j\BP_j}(1-1/p)\right).
\end{equation}
Extend the independent model \eqref{eq:local} to include
all marks and write $u_q$ for the probability of being
exceptional in it. The model avoids a mark with
probability at most $1-1/p$. Allowing all factors in one
interval divides the product by a factor bounded below
by an absolute positive constant, by Mertens' theorem.
Summing over the choices of fewer than $4K$ intervals
to allow gives
\begin{equation}\label{eq:u}
        u_q\ll_K \rho,\qquad
        \rho\ll_{K,C_2} (1+J_0)^{4K}
                      \frac{\ell}{U}H_E(U).
\end{equation}
For the latter bound, before the removal of $E$ the
logarithms range from $C_2\ell$ to a point in $(U/2,U]$,
provided at least one interval occurs. For an empty list
the bound holds by increasing the constant. In particular
the loss from the number of choices here is a power of
$1+\log^+(U/\ell)$, which can be much smaller than a
power of $\ell$.

%% file: comparison.tex
\section{Replacing the prime weight on typical quotients}\label{sec:comp}

For the rest of the proof allow implied constants to
depend on the fixed parameters of the statement under
consideration. We choose the exponents in logarithmic savings
before $K$. A typical quotient provides a product of
$K$ primes as in \eqref{eq:hughes}. To choose just one
such product, a Ramar\'e identity would average over the
choices with reciprocal multiplicity, as in
\cite[Lemma 2.3]{KC} and \cite[Lemma 14]{Hughes}.
For $\OO^\sharp$ we need the least prime in each
selected interval. We will separate these comparisons
by a finite Fourier series.

\begin{prop}\label{prop:typ}
Fix $\theta,\kappa$ as in Section~\ref{sec:select}.
For every $A>0$ one may choose the parameters
$K,B,C_2$ there so that, uniformly for $1\le Q\le X$,
$1\le U\le L^\theta/2$ and intervals $I\subseteq(0,X]$,
\begin{equation}\label{eq:typ}
 \st_{q\sim Q}\left|
 \sum_{\substack{n\in I,\ n>a\\ n\equiv a\bmod q\\
               (n-a)/q\ \typ}}
      (\Lambda-\Lambda_z)(n) F_q(\OO^\sharp((n-a)/q))
                       \right|\ll X L^{-A}.
\end{equation}
Here the $F_q$ are arbitrary functions of modulus at
most one and $z=L^B$. They may also use the entire
remaining cofactor $u'$ of $u=(n-a)/q$. The estimate
also holds if we take the last $4K$ hits for $J$,
or begin the selection at a later index in \eqref{eq:bands}.
Increasing $B,C_2$ preserves the conclusion with the corresponding model and intervals.
\end{prop}

\begin{proof}
First take $I=(x,2x]$ with $XL^{-D_0}\le x\le X/2$,
$D_0$ fixed. Multiply each inner sum by a complex number
of modulus one to remove the absolute value and put
this factor into $F_q$.

\subsect{Comparing cell indices}
In each selected interval divide $(\lambda_j,2\lambda_j]$
into $N=\lceil L^{4A+40}\rceil$ equal cells and let
$i(p)\in\{1,\ldots,N\}$ be the cell of $\log p$.
For $C_2>4A+40$ the sum of reciprocals of the primes
in any one cell is
\[
      \le \lambda_j/N+O(\exp(-\lambda_j))
                         \ll L^{-4A-38},
\]
by summing over integers. The sum in each whole
interval is bounded by Mertens' theorem. Call it a
collision if $n-a$ is divisible by $pp'$ for two marks
of one cell in any interval of \eqref{eq:bands}, allowing
$p=p'$. By summing first over such pairs, the number
of $a<n\le X$ with a collision is
\[
          \ll X(1+J_0)L^{-4A-38}+\exp(2U).
\]

Fix a candidate $J$, which determines $J^+$. For an
integer $w\ge1$ put
\[
     g_J(w)=
       \prod_{j\in J\setminus J^+}\ind_{\exists\,p\in\BP_j:\ p\mid w}
       \prod_{\substack{j<\max J\\j\notin J}}
                   \ind_{\nexists\,p\in\BP_j:\ p\mid w}.
\]
For $j\in J^+$ let $l_j(w)$ be the least cell index
of any prime factor of $w$ in $\BP_j$, or $N+1$ if
there is none. For $b=\prod_{j\in J^+}p_j$ with
$p_j\in\BP_j$ and $b\mid u=(n-a)/q$, use the weight
\begin{equation}\label{eq:choose}
     g_J(u/b)\prod_{j\in J^+}\ind_{i(p_j)<l_j(u/b)} .
\end{equation}
This can be one only if the first $4K$ hits are $J$
and each chosen prime has the unique lowest cell among
all the marks in its interval dividing $u$, with multiplicity.
For the last $4K$ hits replace $j<\max J$ by $j>\min J$,
using only indices present in the list. An initial
segment of indices can be dropped throughout.
Hence at most one pair $J,b$ contributes, even on collisions.
Off collisions exactly one contributes for typical $u$,
and then $w=u/b$ is the remaining cofactor $u'$.

Given $J$, $w$ and the group indices $\bd i$ of the
$p_j$, all data for the test can be reconstructed off
collisions. Indeed $\OO(u)$ is obtained from $\OO(w)$
by adding one to both counts in the group of each
$p_j\le Z$, since $p_j\nmid w$. No $p_j$ belongs to
$E$. Denote the value of the test calculated by this
rule by $F_{q,J,\bd i}(w)$, extending by zero on
undefined data. Replacing the test on typical quotients
by the sum of this expression with \eqref{eq:choose}
costs $O(XL^{-A-2})$ overall. In fact each $n$ gives at
most $\tau(n-a)$ moduli, both weights are $O(L)$, and
we can use Cauchy's inequality on the collisions with
$\sum_{u\le 2X}\tau(u)^2\ll XL^3$.

\subsect{Separation}
Write $e(t)=\exp(2\pi\mathrm i t)$, $N_1=2N+1$,
and $g=\ind_{[1,N]}$ on $\ZZ/N_1\ZZ$. Then
\[
   \ind_{i<l}=\sum_{r\bmod N_1}\widehat g(r)
                    e(r(l-i)/N_1),\qquad
   \widehat g(r)=\frac1{N_1}\sum_{d=1}^N e(-rd/N_1)
\]
for the cell indices here, since $-N\le l-i\le N$.
By a geometric sum $|\widehat g(r)|\ll 1/(1+|r|)$
for $|r|\le N$. Thus expansion of \eqref{eq:choose}
costs only $O(1+\log N)^K$ in the sum of absolute
values of the coefficients.

Fix the frequencies $r_j$, a pattern $J$ and indices
$\bd i$. Write $n-a=bv$, so $b\mid(n-a)/q$ is exactly
$q\mid v$ for $q\mid n-a$. The sum to estimate becomes
\[
       \sum_{v\ge1} c(v)
          \sum_{\substack{b\in\cA\\ x<bv+a\le2x}}
              \xi(b)(\Lambda-\Lambda_z)(bv+a),
\]
where
\[
       c(v)=\st_{\substack{q\sim Q\\q\mid v}}
                  g_J(v/q)F_{q,J,\bd i}(v/q)
                  \prod_{j\in J^+} e(r_j l_j(v/q)/N_1).
\]
Here $\cA$ uses the full intervals of $J^+$. On the
$j$-th of these intervals $\xi(p)$ imposes membership
in $\BP_j$ and the required group, and includes the
factor $e(-r_j i(p)/N_1)$. The intervals are disjoint,
so this is a single permissible function of primes.
In particular $c(v)$ is independent of the choice of
the $K$ primes. It satisfies $|c(v)|\le\tau(v)$.

For $|c(v)|>L^{C_3}$ use the upper bound
$L^{-C_3}\tau(v)^2$. Since $b$ divides $n-a$, the cost
per pattern and choice of indices is
\[
       \ll L^{1-C_3}\sum_{a<n\le X}\tau(n-a)^3
                    \ll X L^{8-C_3}.
\]
For the last estimate we used $\tau^3\le\tau_8$, with
$\tau_j$ the number of ordered factorizations into $j$
positive factors. In general $\tau^i\le\tau_{2^i}$ for
fixed positive integers $i$, and summing $\tau_j(n)$
up to $X$ costs $O_j(XL^{j-1})$. For the remaining
coefficients apply \eqref{eq:hughes} and multiply by
$L^{C_3}$.

Choose $C_3>A+14$ and apply the input with
$A'>A+C_3+6$. This fixes $K$ before we sum over the patterns,
indices and frequencies. The total cost is
\[
       \ll_K (1+J_0)^{4K}(1+m)^K(1+\log N)^K\ll L
\]
for $m\le L^{\xi_0}$ groups, on choosing $\xi_0 K<1/2$.
This includes $m\le\exp(\sqrt\ell)$ for large $X$.
Thus the argument on a dyadic interval has room for
two extra logarithmic savings. For an arbitrary prefix
start at its right endpoint and divide by two until the
lower bound on $x$ would fail. On the remaining part,
summing $L\tau(n-a)$ for $a<n\le 2XL^{-D_0}$ suffices
if $D_0>A+5$. Subtract two prefixes. The intervals in
\eqref{eq:bands} have stayed fixed throughout.
\end{proof}

\subsect{From tests to measures}
For a counting interval $I$ in $[XL^{-D_0},X]$ let
$\nu_{q,\typ}(I)$ be the counting measure of the primes
in \eqref{eq:measure} with typical quotient, before
subtracting the reference measure. Write
$\nu^{\,z}_{q,\typ}(I)$ for the corresponding measure
on integers with weights $\Lambda_z(n)/\log n$.
Then for every desired $A$ we have
\begin{equation}\label{eq:typmeas}
       \st_{q\sim Q}
       \|\nu_{q,\typ}(I)-\nu^{\,z}_{q,\typ}(I)\|_1
                                  \ll X L^{-A}.
\end{equation}
Indeed, use the sign at each observation for $F_q$.
Partial summation in \eqref{eq:typ} is valid with these
tests fixed, since the right side is uniform in the
endpoint even after summing over moduli. Proper prime
powers cost $O(X^{1/2+o(1)})$ in total, by counting the
divisors of $n-a$. The elementary duality just used will
also allow the observation of a positive part by choosing
an indicator in place of a sign.

%% file: model.tex
\section{The law under the sieve weight}\label{sec:model}

A comparison by divisibility alone would lose the number
of tests if we used it once for each possible observation.
Instead we sort the quotient by its entire part supported
on the small primes. We will restrict that part only in
size and pay for its tail using positivity.

\subsect{A sieve estimate}
We recall the form of the fundamental lemma that we use.
For an interval of length $N$, exclude $\rho_p<p$ classes
at each prime $p\le z_1$, with $0\le \rho_p\le j$ for
a fixed integer $j\ge1$. At level $D\ge z_1^2$ the count
of integers remaining is
\begin{equation}\label{eq:sieve}
 N\prod_{p\le z_1}(1-\rho_p/p)
      \big(1+O_j(\exp(-c_j\log D/\log z_1))\big)
           +O_j\big(D(\log(2D))^{j-1}\big).
\end{equation}
This follows from \cite[Theorem 3.6]{Sieve} with
$g(p)=\rho_p/p$. Indeed $g(p)\le j/p$ and
$g(p)\le j/(j+1)$ give its dimension condition
by Mertens' theorem. On squarefree $d$ the remainder
is at most $\prod_{p\mid d}\rho_p\le\tau_j(d)$ by the
Chinese remainder theorem. The estimate holds with $D$
replaced by its integer part and with the upper limit
on the primes rounded down. We only use the upper bound
if $\log D/\log z_1$ is bounded. When all classes are
excluded at some prime we can take the count and the
product to be zero.

\begin{lem}\label{lem:model}
Let $q\sim Q$, $(q,a)=1$, $M=X/Q$, $h=\log M$,
$z=L^B$ with $B\ge2$ fixed. Suppose
$\max(Z,z)\le W\le M^{1/32}$ and $I\subseteq(0,X]$
is an interval above $a$. Let $\lambda_q^z(I)$ count the
integers of $I$ in the class of $a$ with weight
$\Lambda_z(n)$ at the observation of $(n-a)/q$.
Then for some absolute $c>0$,
\begin{equation}\label{eq:model}
 \left\|\lambda_q^z(I)-\frac{|I|}{\ph(q)}\mu_q\right\|_1
 \ll \frac{|I|}{\ph(q)}
             \left(\exp(-c h/\log W)+L/z\right)
                 +M^{1/2}L^2 .
\end{equation}
\end{lem}

\begin{proof}
First keep all valuations at primes $p\le W$, $p\nmid a$.
Use \eqref{eq:local} for $p\le z$, and for $z<p\le W$
use ordinary geometric tails $p^{-j}$. Denote the law of
the corresponding product of prime powers by $\mu'$.
We count $n=a+qm$ with the part of $m$ supported on
these primes equal to a specified $d\le M^{1/4}$.
Write $m=dv$. We exclude
\[
  p\mid v\quad(p\le W,\ p\nmid a),\qquad
  p\mid a+qdv\quad(p\le z).
\]
Apply \eqref{eq:sieve} with $j=2$ and $D=M^{1/4}$ to
the interval of length $|I|/(qd)$ for $v$.
Multiply by $\prod_{p\le z}(1-1/p)^{-1}\ll\log z$.
The resulting main term is
\begin{equation}\label{eq:factor}
              \frac{|I|}{q}
                \prod_{\substack{p\mid q\\p\le z}}(1-1/p)^{-1}
                  \mu'(\{d\}).
\end{equation}

To see this at a prime $p\le z$, first suppose $p\nmid a$.
Write $j=v_p(d)$. If $p\mid q$, the only exclusion
is $p\mid v$. The density after normalization and the
factor $p^{-j}$ from $1/d$ give $p^{-j}$, which equals
$(1-1/p)^{-1}\PP(Y_{q,p}=j)$. If $p\nmid q$ we have two
exclusions for $j=0$ and one for $j>0$. This gives
$(p-2)/(p-1)$ and $p^{-j}$ respectively, including the
impossible case $p=2$, $j=0$. At $p\mid a$ we have
$p\nmid qd$ and only the condition on $a+qdv$ occurs.
It cancels the normalization. At the remaining primes
$z<p\le W$ the density is the ordinary one.

The error for each $d$ is at most \eqref{eq:factor}
times $O(\exp(-c h/\log W))$ plus $O(M^{1/4}L^2)$.
The total mass without prescribing $d$ is given by the
same sieve with just the exclusions on $n$, hence by
\eqref{eq:factor} with the probability replaced by one
and the same errors. For a random integer $d$ of law
$\mu'$,
\[
                     \E d^{1/\log W}\ll 1.
\]
Indeed, writing $\sigma=1/\log W$, the local expectations
are $1+O((p^\sigma-1)/p)$ by a geometric series,
uniformly for large $W$. Their product is bounded since
$p^\sigma-1\ll\sigma\log p$ and
$\sum_{p\le W}(\log p)/p\ll\log W$. Thus the model tail
$d>M^{1/4}$ has probability $O(\exp(-h/(4\log W)))$.
Subtract the count for the smaller $d$ from the total
mass to bound the actual tail. Both tails are positive,
so their sum controls the sum of absolute differences
there. The additive errors total $O(M^{1/2}L^2)$.

Finally the omitted factors for $p\mid q$, $p>z$ change
the prefactor by a relative $O(L/z)$. Replacing the
geometric laws for $p>z$ by \eqref{eq:local} costs
$O(\sum_{p>z}p^{-2})=O(1/z)$ in the norm, by telescoping
the product of probability measures. Applying any common map
to the valuations can only decrease the norm. Thus
\eqref{eq:model} also holds for $\OO^\sharp$ provided
$W\ge\exp U$, since this covers every mark.
\end{proof}

Write $\nu_q^z(I)$ for the measure with weights
$\Lambda_z(n)/\log n$ on the whole class.
For $I$ in $[XL^{-D_0},X]$, partial summation in
\eqref{eq:model} gives, for any fixed $A>0$,
\begin{align}
 \left\|\nu_q^z(I)-\frac{\pi(I)}{\ph(q)}\mu_q\right\|_1
 &\ll \frac{|I|}{L\ph(q)}
             \left(\exp(-c h/\log W)+L/z\right) \notag\\
 &\hspace{9mm}{}+M^{1/2}L+\frac{XL^{-A}}{\ph(q)}.         \label{eq:modelp}
\end{align}
The last term comes from the prime number theorem for
the ordinary prime count. One can perform the partial
summation after testing against the sign of each
difference. In particular when $M\ge X^{1/3}$ and
$\log W\le L^{1-\gamma'}$ for some fixed $\gamma'>0$,
the sum over $q\sim Q$ of the left hand side saves any
prescribed power of $L$ against $X$ on choosing $B,A$
sufficiently large. This remains true if we extend the
observation by the indicator of being typical, provided
$W$ also includes all marks. The full valuation comparison
in the proof gives this last assertion.

%% file: exceptions.tex
\section{Sieving the modulus}\label{sec:exc}

We need estimates for primes $P=a+qm$ with exceptional $m$.
Here $M=X/Q\ge L^{C_0}$, $h=\log M$, $1\le U\le h/64$,
and $2\le z\le M^{1/64}$. Let $\mathcal B$ consist of
the exceptional positive integers up to $2M$. Write
$f(d)=d/\ph(d)$, and use $\rho$ from \eqref{eq:rho}.
The same estimates will be used with all positive integers
up to $2M$ and $\rho=1$. In particular
\begin{equation}\label{eq:rholow}
                         \rho\gg 1/h
\end{equation}
by Mertens' theorem.

\subsect{Bounds in the quotient}
Let $J$ be an interval of length $N\ge M^{3/4}$, and
$q\sim Q$, $(q,a)=1$. Then
\begin{align}
  \sum_{m\in\mathcal B\cap J}\Lambda_z(a+qm)
                    &\ll N f(q)\rho, \label{eq:zexc}\\
  \#\{m\in\mathcal B\cap J:a+qm\ \text{prime}\}
                    &\ll N f(q)\rho/h . \label{eq:pexc}
\end{align}
Define the sieve weight to be zero on nonpositive integers.
First allow all primes in any set of fewer than $4K$
intervals of \eqref{eq:bands} and exclude $p\mid m$
at all remaining marks. Also exclude $p\mid a+qm$ for
$p\le z$ or $p\le M^{1/16}$, respectively. If both
conditions occur at a prime and $p\nmid q$, the two
classes are distinct, since $p\nmid a$. We use
$1-2/p\le(1-1/p)^2$ there. When $p\mid q$, the
condition on $a+qm$ is void. These omissions cost at
most $f(q)$.

Apply \eqref{eq:sieve} at level $M^{1/2}$ with $j=2$.
The product of the factors $1-1/p$ for the required
exclusions, counting a prime twice if necessary, is
$\gg h^{-2}$. The additive error is absorbed by the
resulting upper bound. Each allowed interval costs a
bounded factor as in \eqref{eq:u}. Sum over these choices,
or omit all the conditions on $m$ if $\rho=1$.
For \eqref{eq:zexc} the normalization cancels the
product from $p\le z$. For \eqref{eq:pexc} that product
with $z$ replaced by $M^{1/16}$ is $O(1/h)$, and
primes at most $M^{1/16}$ cost at most $M^{1/16}$
in all. This proves both estimates.

\subsect{An average of local factors}
The bound \eqref{eq:pexc} is sufficient for $Q\le\sq$.
For larger moduli we will sieve in $q$, following
\cite[Section 4.5, in particular Proposition 4.17]{BB}
and \cite[Proposition 2.6]{BBmore}. We give a mean
estimate for the factors at the primes of bad reduction
of the system of linear forms. Bounding them by their
maximum can cost a factor of order $\log\log X$ per
form, which would be too large in \eqref{eq:short}.

For each fixed nonnegative integer $i$ and every integer
$0\le u\le2M$ we claim
\begin{equation}\label{eq:fmean}
     \sum_{\substack{m\in\mathcal B\cap J\\m\ne u}}
                        f(|m-u|)^i\ll_i N\rho.
\end{equation}
For $d\le M^{1/4}$,
\begin{equation}\label{eq:class}
 \#\{m\in\mathcal B\cap J:m\equiv u\bmod d\}
                      \ll (N/d)\rho f(d).
\end{equation}
Indeed, for each choice of allowed intervals run
\eqref{eq:sieve} in the progression at level $M^{1/4}$
with $j=1$, dropping the conditions at $p\mid d$.
The product before dropping them is $\gg1/h$ and
$N/d\ge M^{1/2}$. Sum over the choices as above.

Expand $f(n)^i=\sum_{d\mid n}g_i(d)$, with $g_i$
multiplicative, nonnegative, supported on squarefree
integers, and $g_i(p)=(1-1/p)^{-i}-1\ll_i 1/p$.
For $d\le M^{1/4}$ use \eqref{eq:class} and
$\sum_d g_i(d)f(d)/d\ll_i1$. For the remaining $d\le2M$
use $N/d+1$ to bound the number of terms. This costs
\[
  \ll N M^{-1/8}\sum_d\frac{g_i(d)}{\sqrt d}
              +\prod_{p\le2M}(1+g_i(p))
  \ll_i N M^{-1/8}+h^i.
\]
Together with \eqref{eq:rholow} this proves
\eqref{eq:fmean}.

\subsect{Fixed moments}
Use either of the measures
\[
        \xi_q=\frac1{\ph(q)}
       \quad\text{or}\quad
        \xi_q=\frac{\ind_{q\ \mathrm{prime}}\log(2Q)}{\ph(q)}
                         \qquad(q\sim Q,\ (q,a)=1).
\]
Their masses are bounded, by $\sum_{q\le x} f(q)\ll x$
from the expansion above, and the prime number theorem,
respectively.

\begin{lem}\label{lem:fixed}
Fix $s\ge1$ and $D>0$, and suppose $L^{-D}\le\sigma\le1$.
For an interval $I\subseteq(0,X]$ of length $\sigma X$
let $N_q(I)$ count the primes $P\in I$ of the form
$a+qm$ with $m\in\mathcal B$. For $C_0$ sufficiently large,
\begin{equation}\label{eq:fixed}
      \st_{q\sim Q}\xi_q
           \left(\frac{L\ph(q)}{\sigma X}N_q(I)\right)^s
                         \ll \rho^s .
\end{equation}
\end{lem}

\begin{proof}
For $Q\le\sq$ apply \eqref{eq:pexc} with $N=\sigma X/q$
and use $h\ge L/2$. Suppose $Q>\sq$. By H\"older we
can take $s$ integral. Split the modulus interval into
$O(1/\sigma)$ intervals of length comparable to $\sigma Q$.
On each such interval all possible $m=(P-a)/q$ lie in
a common interval $J$ of length $O(\sigma M)$, since
$1/q$ varies by $O(\sigma/Q)$. We can take its length
to be at least $\sigma M\ge M^{3/4}$.

Expand the power, distinguishing $j\le s$ distinct
integers $m_1,\ldots,m_j$ of $\mathcal B\cap J$.
Write
\[
     \Delta=\prod_{i=1}^j m_i\prod_{i<i'}|m_i-m_{i'}|.
\]
Set $e=1$ if we restrict to prime moduli, and $e=0$
otherwise. For fixed $m_i$ the number of $q$ in our
interval with all the required primalities is
\begin{equation}\label{eq:multi}
        \ll_{a,s}\frac{\sigma Q}{L^{j+e}}f(\Delta)^{j+e}.
\end{equation}
At each $2(j+1)<p\le Q^{1/8}$ not dividing $a\Delta$
there are $j+e$ distinct excluded classes, from $m_iq+a$
and, if $e=1$, from $q$. The values exceed these primes.
Apply \eqref{eq:sieve} with level $Q^{1/2}$, using
$1-(j+e)/p\le(1-1/p)^{j+e}$ and $\log Q\asymp L$.
The error $O_s(Q^{1/2}L^{j+e-1})$ is absorbed.

By submultiplicativity of $f$ and H\"older on the
$j(j+1)/2$ factors of $\Delta$, the sum of
$f(\Delta)^{j+e}$ over distinct choices is
$O_s((\sigma M\rho)^j)$. In each power sum keep all
but one variable fixed and use \eqref{eq:fmean} with
$u=0$ or $u=m_{i'}$. For the other variables use
\eqref{eq:fmean} with $i=0$. Thus after summing over the
intervals of moduli and using $\ph(q)^{s-1}\le(2Q)^{s-1}$,
the left side of \eqref{eq:fixed} is
\[
              \ll_s\sum_{j=1}^s
                      \left(\frac L{\sigma M}\right)^{s-j}\rho^j
                  \ll_s \rho^s,
\]
since $\sigma M\rho\ge L$ for large $C_0$.
\end{proof}

%% file: moments.tex
\section{The error on a single scale}\label{sec:moments}

\subsect{A common grid}
We first reduce the variation to a sum on a fixed
partition. Define for an interval $I$ in $(0,X]$
\[
    A_q(I)=\frac{\ph(q)}{\pi(X)}\|e_q(I)\|_1,\qquad
    A_q^+(I)=\frac{\ph(q)}{\pi(X)}\|e_q(I)\|_+.
\]
Let $F>0$ be fixed. Take a grid $\mathcal G$ of
$\lceil L^{D_1}\rceil$ equal intervals in $(0,X]$,
where $D_1$ is sufficiently large in terms of $F$
and the parameters of \eqref{eq:T}. We may refine it by
$O(L^{D_1})$ further points. If $M\ge L^{C_0}$ with
$C_0$ sufficiently large, then
\begin{equation}\label{eq:grid}
    T_q\le\sum_{I\in\mathcal G}A_q(I)+O(L^{-F}),
    \qquad
    T_q^+\le\sum_{I\in\mathcal G}A_q^+(I)+O(L^{-F}).
\end{equation}

Indeed the total of $A_q(I)$ over any partition is
$O(L)$, by the total mass of the two positive measures
and the elementary bound for integers in a progression.
Individually
\begin{equation}\label{eq:triv}
          A_q(I)\ll L(|I|/X+1/M).
\end{equation}
For $r>1$ and $H'>0$, the intervals of a partition with
length at most $XL^{-H'}$ contribute
$O(L(L^{1-H'})^{r-1})$ to the sum of $r$-th powers,
provided $C_0\ge H'$. Choose $H'$ large enough that
this is $O(L^{-rF})$. There are at most $L^{H'}$
other intervals. For $r=1$ keep every interval and
use $H'=H$. Bound the remaining norm by a sum. Each
kept interval is the union of complete grid cells and
at most two end pieces. The functions $A_q$ and $A_q^+$
are subadditive under this decomposition. Estimate
the end pieces by \eqref{eq:triv}, taking
$\min(D_1,C_0)>H'+F+2$. This proves \eqref{eq:grid}.
We may also discard an initial part of length $XL^{-D_0}$
for $D_0>F+2$ at the same cost by its two total masses.

There is a reason for the restriction in \eqref{eq:T}
when $r=1$. For the ordinary count, separating the
primes into singletons gives normalized sum
$1+(\ph(q)-2)\pi(X;q,a)/\pi(X)$. It is at least one
as soon as $\ph(q)\ge2$.

\subsect{The comparison on the grid}
On the part above $XL^{-D_0}$ put
\[
   E_q^{\typ}=\frac{\ph(q)}{\pi(X)}
      \sum_{I\in\mathcal G}
          \|\nu_{q,\typ}(I)-\nu^{\,z}_{q,\typ}(I)\|_1,
\]
cutting the cells at the new left endpoint and using
only the retained parts. By \eqref{eq:typmeas}, for either
measure $\xi_q$ of Section~\ref{sec:exc},
\begin{equation}\label{eq:gridtyp}
  \st_{q\sim Q}\xi_q E_q^\typ\ll L^{D_1+2-A}.
\end{equation}
Also $E_q^\typ\ll L$, since $\Lambda_z(n)/\log n\ll1$
here. Thus for any fixed $s\ge1$ we can make the
$s$-th moment $O(L^{-sF})$ by choosing $A$ sufficiently
large after $D_1,F,s$, and then $K,B,C_2$ as in
Proposition~\ref{prop:typ}. The powers in the grid and
the cutoff are independent of these three parameters.

\begin{proof}[Proof of Theorem~\ref{th:far}]
We prove the estimate for $\OO^\sharp$, which suffices
for $\OO$ by projection. Use $F=4$ and choose $B>F+2$ as well as satisfying the
comparison. Put
\[
       U=\frac b{C_6(1+\log Y)},\qquad W=\max(z,Z,\exp U),
\]
where $C_6\ge64$ and $cC_6\ge1$ for the constant in
\eqref{eq:modelp}. Choose $C_0$ after all these parameters, so that
$U\ge1$, $z\le M^{1/64}$ and the size requirements on
$M$ hold. The number of intervals in \eqref{eq:bands}
is $O(1+\log Y)$. By \eqref{eq:u},
\begin{equation}\label{eq:rf}
        \rho\ll\min\left(1,(1+\log Y)^{4K+1} H_E(b)/Y\right).
\end{equation}
If $W>M^{1/32}$ then $Z>M^{1/32}$ and the exponential
on the right of \eqref{eq:far} is bounded below. In this
case use the two total masses with Lemma~\ref{lem:fixed}
for all quotients, $\rho=1$. The primes $P\le a$ cost
$O_a(L/M)$ after normalization. This proves the estimate
in this case.

Suppose $W\le M^{1/32}$. On the retained grid add and
subtract the measure for the whole class with weight
$\Lambda_z(n)/\log n$. The typical parts of the two
counts differ in the sum of norms by at most
$E_q^\typ$ after normalization. The costs of the
exceptional parts are bounded by their full positive
masses. Use \eqref{eq:zexc} on the whole quotient
interval and Lemma~\ref{lem:fixed} for $\sigma=1$.
Together they cost $O(\rho)$ in the norm on the left
of \eqref{eq:far}.

For the comparison of the whole sieve measure with
the model, sum \eqref{eq:modelp}. The lengths sum
to at most $X$. The normalized cost is at most
\[
    \ll \exp(-c h/\log W)+L/z+
                   L^{D_1+2}M^{-1/2}+L^{D_1+1-A}.
\]
The last three terms are $O(L^{-F})$ on increasing
$A,B,C_0$ in this order. When $W=z$, the first term
is $\ll_B1/Y$ by $h/\ell\ge Y$. When $W=\exp U$
it is at most $1/Y$ by the choice of $C_6$. For $W=Z$
use the exponential in \eqref{eq:far}. Combining
\eqref{eq:grid}--\eqref{eq:rf} by the triangle
inequality proves the result with $C_1=4K+1$, including
the single scale assertion of Theorem~\ref{th:deletion}.
\end{proof}

Since $Y\to\infty$ in \eqref{eq:short}, this proves
Theorem~\ref{th:one} by $D_q(X)\le T_q$ with $Z=1$.

\begin{cor}\label{cor:local}
Let $D>0$ be fixed and let $I_0\subseteq (X/4,X]$ be
a common interval of length at least $XL^{-D}$.
Theorem~\ref{th:far} holds with partitions of $I_0$
and normalization by $\pi(I_0)$ in place of $\pi(X)$,
allowing the constants to depend also on $D$.
\end{cor}

\begin{proof}
Put $\sigma=|I_0|/X$. By the prime number theorem
$\pi(I_0)\asymp\sigma X/L$. Include both endpoints in
the grid and use $F>D+4$ before changing normalization.
The typical errors and the additive errors in
\eqref{eq:modelp} can absorb the factor $O(L^D)$
by increasing the exponents as above. The main errors
in that estimate are proportional to length. Use
\eqref{eq:zexc} with $N=\sigma X/q$ and
\eqref{eq:fixed} with this $I_0$ for the exceptional
masses, or for all quotients in the large $W$ case.
\end{proof}

%% file: windows.tex
\section{Simultaneous estimates}\label{sec:window}

For the lower bound in Theorem~\ref{th:windows} we can
simply omit the primes with exceptional quotient. For
the upper bound, using a fixed moment and paying for
every interval would give an unsatisfactory starting
point. We need an estimate uniform in the order of the
moment. Compare the discussion in \cite[Section 2.1]{BBmore}.

\subsect{A sieve with a growing number of forms}
Suppose $Q\ge\sq$, $M=X/Q$, $h=\log M\ge\ell^2$.
For $1\le k\le2\ell$ and distinct positive integers
$m_1,\ldots,m_k\le2M$ we have
\begin{equation}\label{eq:kforms}
  \#\{q\sim Q:a+m_i q\ \text{prime for every }i\}
          \le Q\left(\frac{C_a k}L f((2k)!\Delta)\right)^k
\end{equation}
with $\Delta=\prod_i m_i\prod_{i<i'}|m_i-m_{i'}|$
and a constant independent of $k$.

To prove this choose $z_1=Q^{1/(100k)}$ and put
\[
           F=|a|\prod_i m_i\prod_{i<i'}|m_i-m_{i'}|.
\]
At primes $2k<p\le z_1$ with $p\nmid F$ exclude
the $k$ classes given by the forms. Their values exceed
$z_1$. Put $g(p)=k/p$ at these primes and zero elsewhere.
Selberg's sieve \cite[Theorem 4.1]{Sieve} with
$D_2=Q^{1/4}$ bounds the count by
\[
  \frac Q{\mathcal J}+\sum_{d\le D_2}(3k)^{\omega(d)},
  \qquad
  \mathcal J=\sum_{d\le\sqrt{D_2}}\mu(d)^2
                  \prod_{p\mid d}\frac{g(p)}{1-g(p)},
\]
where $\mu$ is the M\"obius function and $\omega$ counts
distinct prime factors. Indeed the counting remainder
at a squarefree $d$ is at most $k^{\omega(d)}$.

Independently select each prime with probability $g(p)$.
Then $\mathcal J\prod_p(1-g(p))$ is the probability
that the product is at most $\sqrt{D_2}$. The expected
logarithm of the product is at most
$k(\log z_1+O(1))<(\log Q)/16$. Markov's inequality
therefore gives
\[
 \mathcal J^{-1}\le 2\prod_p(1-g(p))
     \le 2\left(f((2k)!\,F)\prod_{p\le z_1}(1-1/p)\right)^k
     \le 2\left(\frac{C_a k f((2k)!\Delta)}{L}\right)^k .
\]
The remainder is at most
\[
      \sum_{d\le D_2}\tau_{3k}(d)
          \le D_2(1+\log D_2)^{3k-1}=Q^{1/4+o(1)}.
\]
It is absorbed on increasing the constant, since
$L^{-2\ell}=Q^{-o(1)}$.

\subsect{Large prime divisors of the differences}
Fix $D>0$. For a cell $J$ in the quotient variable of length
$N=L^{-D-3}M$ and $k=\lceil\ell\rceil$ we have
\begin{equation}\label{eq:growmean}
 \sum_{\substack{m_1,\ldots,m_k\in\mathcal B\cap J\\
                         \mathrm{distinct}}}
          f((2k)!\Delta)^k\le(CN\rho\log(2k))^k .
\end{equation}
We will use this also with the first few intervals of
\eqref{eq:bands} omitted, possibly a growing number, and
with $\mathcal B,\rho$ formed from the remaining intervals.

Count all primes up to $k^8$ once in $f((2k)!\Delta)$,
before separating the factors of $\Delta$. By Mertens'
theorem they cost $O(\log(2k))$. Put
$f_>(u)=\prod_{p\mid u,\ p>k^8}(1-1/p)^{-1}$. Then
\eqref{eq:fmean} with $f_>$ in place of $f$ is uniform
for integers $0\le i\le k^3$. Indeed the corresponding
coefficients $g_i$ vanish at $p\le k^8$, and
$g_i(p)\le2i/p$ otherwise, by
$(1-1/p)^i\ge1-i/p$. Thus
\[
           \sum_{d}\frac{g_i(d)}{\sqrt d}
                         \le\exp(O(i/k^4))\ll1.
\]
Use \eqref{eq:class} for $d\le M^{1/4}$, with
$f(d)\ll\sqrt d$. For $d>M^{1/4}$ there are at most
$4M/d$ choices with $m\ne u$ and $d\mid m-u$, so the
tail costs $O(M^{7/8})\ll N\rho$ by \eqref{eq:rholow}.
Now apply H\"older as after \eqref{eq:multi} to the
$k(k+1)/2$ factors of $\Delta$, all with the function
$f_>$. In each power sum the exponent on one
factor is $k^2(k+1)/2\le k^3$. Sum in one variable
by the uniform estimate, then use $\#(\mathcal B\cap J)
\ll N\rho$ for each of the other variables. The bound
$(CN\rho)^k$ survives the geometric mean, proving
\eqref{eq:growmean}.
This step removes the dependence on $\log h$ that
would come from taking the maximum of $f$.

\subsect{A grid in the quotient}
Let $A,D>0$ be fixed, $h\ge c_0\ell^{2+\eta}$ for fixed
$c_0,\eta>0$. Use $U\le\min(h,L^\theta)/64$ and allow
the same initial omissions as above. Except for
$O(QL^{-A-4})$ moduli $q\sim Q$ coprime to $a$,
\begin{equation}\label{eq:allx}
      N_q(I)\ll\ell\log(2\ell)\rho\frac{|I|}{L\ph(q)}
      \quad\text{for all }I\subseteq(0,X],\quad
                          |I|\ge XL^{-D-1}.
\end{equation}
If $Q<\sq$ this follows from \eqref{eq:pexc}.
For larger $Q$ cover $(0,2M]$ by consecutive cells
of length $\delta M$, where $\delta=L^{-D-3}$.
Allow the last cell to extend past $2M$.
For one cell let $X_q$ be the number of $m\in\mathcal B$
in it giving a prime $a+qm$. For $k=\lceil\ell\rceil$ sum the
falling factorial $(X_q)_k=X_q(X_q-1)\cdots(X_q-k+1)$.
By \eqref{eq:kforms} and \eqref{eq:growmean},
\[
      \sum_{q\sim Q}(X_q)_k
         \le Q\left(C k\log(2k)\,\delta M\rho/L\right)^k .
\]
The term in parentheses exceeds $2k$ for large $X$ by
\eqref{eq:rholow}. If $X_q\ge2k$ the falling factorial
is at least $(X_q/2)^k$. Therefore, for any fixed $A_1>0$,
\[
               X_q\ll_{A_1} k\log(2k)\,\delta M\rho/L
\]
outside $O(QL^{-A_1})$ moduli. Indeed a sufficiently large
constant to the power $k$ exceeds $L^{A_1}$.
Take $A_1>A+D+8$ and sum the sizes of the exceptional
sets over the cells. For any one $I$ in \eqref{eq:allx}
the quotients meet $O(|I|/(\delta X))$ cells of the grid.
This proves \eqref{eq:allx}, with
$K$ fixed independently of $k$.

\begin{proof}[Proof of Theorem~\ref{th:windows}]
For $y\le Q^3$ use dyadic scales $2y\le X<4y$.
Use only the ordinary
count, with $Z=1$, $\theta=1/4$ and $U=\min(h,L^{1/4})/64$.
On each such scale in the ranges of the theorem we
have $h\ge C_0\ell$ for $C$ sufficiently large in part
(1), and $h\ge c_0\ell^{2+\eta}$ for some fixed
$c_0>0$ in part (2). In both cases $\log Q\asymp L$.
Every interval in question has length at least $XL^{-D-1}$.

Use the grid in the prime variable with $D_1>D+8$,
cutting it at $XL^{-D_1}$. Choose the comparison
parameters so that, by \eqref{eq:gridtyp} and Markov's
inequality, $E_q^\typ\le L^{-D-5}$ on this grid except
for $O(QL^{-A-4})$ moduli. This uses
$\ph(q)\le2Q$. On any interval the normalized costs of
the end pieces and of dropping the initial piece are
$O(L^{1-D_1}+L/M)$, for both prime and sieve weights
on the retained part, and for primes and the reference
on the initial piece. The prime number theorem gives
$\pi(I)\asymp |I|/L$ for these windows.

We can now compare the prime count on typical
quotients to the whole reference count, losing the
exceptional sieve mass. By \eqref{eq:zexc} on the
interval of length $|I|/q$ and \eqref{eq:modelp}
with $W=z$, the relative error, including the grid
errors, is
\begin{equation}\label{eq:werr}
      \ll \rho+\exp(-c h/(B\ell))+L^{-2}
\end{equation}
on taking $B$ large, then $C_0$ sufficiently large.
For a prefix we use $1/\log n\ll1/L$ only on the part
retained. In part (1), $Y=\min(h,L^{1/4})/\ell\ge C_0$
for large $X$. By \eqref{eq:u} with this choice of $U$, since
$K,B,C_2$ were
fixed before $C_0$, the bound \eqref{eq:werr} can be
made less than $\eps$. Adding the remaining primes only
helps. In part (2), \eqref{eq:werr} is
$O(\ell^{-\eta/2})$. Indeed $Y\gg\ell^{1+\eta}$ and
$\ell\log(2\ell)\rho\ll\ell\log(2\ell)(1+\log Y)^{4K}/Y
\ll\ell^{-\eta/2}$. Thus \eqref{eq:allx} bounds the
remaining primes to that precision as well. Primes
$P\le a$ have negligible cost. There are $O(\log Q)$
scales here.

For $y>Q^3$ use Bombieri--Vinogradov with the maximum
over prefixes \cite[(1), p.~529]{PPS} and partial
summation. On each scale $2y\le X<4y$, $2Q\ll X^{1/3}$,
so for any fixed $A_2$,
\[
        \st_{q\sim Q}\sup_{t\le X}|d_q(t)|\ll X L^{-A_2}.
\]
Thus $\sup_{t\le X}|d_q(t)|\le XL^{-D-5}/\ph(q)$
except on $O(QL^{-A-3})$ moduli by taking
$A_2>A+D+8$. This suffices for both bounds, and the
sizes of the exceptional sets sum to $O(Q(\log Q)^{-A})$
over the infinite sequence of scales.
\end{proof}

%% file: whole.tex
\section{The whole factorization}\label{sec:whole}

What happens if we keep the large factors of the quotient
as well? For example, two different primes greater than
$\sqrt{2M}$ cannot both divide a quotient $m\le2M$.
We use a distribution on integers so as to preserve
such constraints. Define
\begin{equation}\label{eq:series}
   \Sa(v)=\prod_p s_p(v),\qquad
   s_p(v)=
   \begin{cases}
     0 & p\mid a,\ p\mid v,\\
     p/(p-1) & p\text{ divides exactly one of }a,v,\\
     1-1/(p-1)^2 & p\nmid av .
   \end{cases}
\end{equation}
This includes $p=2$. In particular
$\Sa(qm)\ll_a f(q)f(m)$.

\subsect{The observation}
Take $1\le Q\le X$ and use $M,h,b,\theta$ as in
Theorem~\ref{th:far}.
Fix $R\ge1$ for the scale and put
\[
           Y_R=\frac{b}{\max(\ell,\log R)},\qquad
           U=b/C_8 ,
\]
where $C_8\ge64$ is a sufficiently large absolute
constant. Use \eqref{eq:bands} with $E$ empty and keep only
the intervals with $\lambda_j\ge\log R$.
For exceptional $m$ record this fact and $m$.
Otherwise take the \emph{last} $4K$ hits for $J$,
reading them in decreasing order. As soon as one
residue modulo four has occurred $K$ times, let $J^+$
consist of its $K$ indices so far. We retain all $4K$
indices in $J$ even if the choice is made earlier.
As before, let $p_j$
be the least prime in $\BP_j$ dividing $m$. Record
\begin{equation}\label{eq:whole}
       J,\qquad
       w=\frac m{\prod_{j\in J^+}p_j},\qquad
       \left(\left\lceil L^\zeta
                 \frac{\log p_j-\lambda_j}{\lambda_j}
                      \right\rceil\right)_{j\in J^+}.
\end{equation}
Here $\zeta>0$ is small and fixed. Denote the observation
in both cases by $\Rec(m)$. It gives the full list of
factors apart from at most $K$ occurrences. For each
of these it determines the logarithm to within relative
error $L^{-\zeta}$. It also gives every exponent up to
$R$. Use \eqref{eq:T} with the signed measure
\begin{equation}\label{eq:wholemeasure}
       \sum_{\substack{m\ge1,\ n=a+qm\in I\\ n\ge2}}
       \left(\ind_{n\ \mathrm{prime}}-\frac{\Sa(qm)}{\log n}\right)
                                              \delta_{\Rec(m)}
\end{equation}
to define $T_q^{\rm full}$.

Let $I_0=(0,X]$, or take $I_0$ as in Corollary~\ref{cor:local}
with the corresponding partitions and normalization.
Denote by $B_q$ the mass of the integer model on the
exceptional quotients, in the same normalization,
\begin{equation}\label{eq:bmass}
    B_q=\frac{\ph(q)}{\pi(I_0)}
       \sum_{\substack{m\ge1\ \mathrm{exceptional}\\
                       n=a+qm\in I_0,\ n\ge2}}\frac{\Sa(qm)}{\log n}.
\end{equation}

\begin{thm}\label{th:whole}
For $s\ge1$ fixed and either measure $\xi_q$ of
Section~\ref{sec:exc}, there are choices of
$K,C_2,\zeta$ and a constant $C_7$ such that, for $Y_R\ge C_7$,
\begin{align}
         B_q&\asymp (1+\log Y_R)^{4K-1}/Y_R,                \label{eq:bsize}\\
    \left(\st_{q\sim Q}\xi_q
                \abs{T_q^{\rm full}-2B_q}^s\right)^{1/s}
          &\ll (1+\log Y_R)^{4K-4}/Y_R.                    \label{eq:alllaw}
\end{align}
Here \eqref{eq:bsize} holds for every $q\sim Q$ with
$(q,a)=1$. One may also take $q=Q=1$ with mass one. If $h\ge L^{\theta+\eps}$ for fixed $\eps>0$,
then, for each fixed $A>0$, with $J_0$ the number of
retained intervals,
\begin{equation}\label{eq:binom}
          B_q=2^{-J_0}\left(\sum_{i=0}^{4K-1}\binom{J_0}i\right)
                    (1+O_A(\ell^{-A})).
\end{equation}
\end{thm}

For instance with $R=1$ the norm of $T_q^{\rm full}$
is $o(1)$ in \eqref{eq:short}. The term $2B_q$ comes
from recording $m$ itself when there are fewer than
$4K$ hits. The factor two reflects our convention in
\eqref{eq:T}. Bansemer and Breyer
\cite[Definitions 9.2--9.3 and Remark 9.11(b)]{BB}
use the same local product at $q=1$. They give a lower
bound from integers with no hits and discuss the size
of the exceptional set. Their basic observation hides
factors also on some of the exceptional integers.
Our main term depends on the specified rule. In the
range of \eqref{eq:binom} the precision in \eqref{eq:alllaw}
distinguishes the three highest binomial terms as $J_0$
tends to infinity, since $2^{-J_0}\asymp1/Y_R$.

Hughes \cite[Lemma 18]{Hughes} makes a comparison
with a product such as \eqref{eq:series} for certain
multiplicative tests. Here an arbitrary function of
the remaining integer is allowed and the test may
depend on the modulus. We use a sieve in just one
of the missing prime factors.

\begin{proof}
Put $\sigma=1$ for $(0,X]$, and $\sigma=|I_0|/X$ in
the local case. Use the fixed grid of
Section~\ref{sec:moments} with $D_1$ sufficiently large and
discard $n\le XL^{-D_0}$ with $D_0$ sufficiently large.
The reduction \eqref{eq:grid} holds with any fixed
saving required here. In its proof use
$O(L^2(|I|/X+1/M))$ in place of \eqref{eq:triv} and
$O(L^2)$ for the total, before local normalization,
since $\Sa(qm)\ll_a L$ for the integers in question.
Take $C_7$ last, so that $M$ exceeds any required
fixed power of $L$.

\subsect{Which counts to compare}
Write $H_R=1+\log Y_R$. Take $C_7$ large enough that
$J_0\ge8K$. We have
\[
  J_0\asymp H_R,\qquad
  \prod_{p\in\bigcup_j\BP_j}(1-1/p)\asymp 1/Y_R
\]
by Mertens' theorem, since the first logarithm lies
between $\max(C_2\ell,\log R)$ and twice this quantity.
In the bounds of Section~\ref{sec:exc} for at most $d$
hits we can use, for each fixed $d\ge0$,
\begin{equation}\label{eq:late}
  \rho_d=\min\left(1,(1+J_0)^d
         \prod_{p\in\bigcup_j\BP_j}(1-1/p)\right)\ll H_R^d/Y_R.
\end{equation}
Indeed, use the same proofs with only the $O_d(H_R^d)$
subsets of at most $d$ intervals left free as choices.
For the primes apply Lemma~\ref{lem:fixed} and for the
model \eqref{eq:fmean} with $u=0$, $i=1$, since
$1/\log n\ll1/L$ on the retained grid. This gives
the upper estimate in \eqref{eq:bsize} and the same
bound in $L^s(\xi_q)$ for the corresponding prime
mass $B'_q$. For at most $4K-4$ hits these bounds
are already of the size on the right of \eqref{eq:alllaw}.

We need two more comparisons. On typical quotients
we compare the two measures with all the recorded
data. For $4K-3$, $4K-2$ or $4K-1$ hits we compare just
the masses. We can still select $K$ indices as above,
since $4K-3>4(K-1)$. Here $J$ consists of all the
hits, and we require absence
on every retained interval outside $J$.

By the proof of Proposition~\ref{prop:typ} and
\eqref{eq:gridtyp} we can replace the prime indicator in
both comparisons by $\Lambda_z(n)/\log n$ with a cost
$O(L^{-4})$ in the norm of \eqref{eq:alllaw}. Indeed,
in the proof the choice of $J^+$ uses only $J$ and
the indicated absence conditions are imposed by
$g_J$. We can designate the indices in \eqref{eq:whole}
by groups of primes in the selected intervals, taking
$0<\zeta<1$ sufficiently small after $K$. For $q=1$
include this divisor in the proof of
Proposition~\ref{prop:typ} and use \eqref{eq:pexc}.

\subsect{The free prime}
It remains to compare $\Lambda_z(a+qm)$ with $\Sa(qm)$
for each modulus separately.
In both comparisons take $j=\max J^+$ and write $m=tp$ where $p=p_j$.
For fixed $t,j$ the hit set is that of $t$ with $j$
adjoined. Check that the rule selects $j$ as required.
Within $\BP_j$ the only condition on $p$ in making
this choice is
\[
          p\le\min\{p'\in\BP_j:p'\mid t\},
\]
with minimum $+\infty$ for an empty set. Equality
is allowed. All the other selected primes and $w$ in
\eqref{eq:whole} are now fixed. This is why the cost
below has no extra sum over patterns.

Write $\lambda=\lambda_j$ and split the prime interval
into dyadic pieces in $(P,2P]$ with $\log P\asymp\lambda$.
Take $B\ge 4$ large enough for the comparison above and
$C_2>100(B+D_1+D+10)$, with $D=0$ in the global case.
In particular $p>z=L^B$. For a subinterval $I_p$ of
one piece, of length at most $H$, $P^{9/10}\le H\le P$,
with $a+qtp\ge2$ and $qtp\le 2X$, we claim
\begin{align}
  &\abs{\sum_{p\in I_p}
       \left(\Lambda_z(a+qtp)-\Sa(qtp)\right)}\notag\\
  &\qquad\ll \frac H{\log P}
     \left(\Sa(qt)\left(\exp(-c\lambda/(B\ell))+L/z\right)
                    +\ell(\log P)^{-4}\right).             \label{eq:free}
\end{align}

If $(a,qt)>1$ or $2\nmid aqt$ both weights vanish.
Otherwise we must exclude one invertible class of $p$
for each prime $r\le z$ with $r\nmid aqt$. Use
\cite[Theorem 3.6]{Sieve} at level $P^{1/20}$ with
$g(r)=1/(r-1)$ at these primes and zero elsewhere.
The active primes are at least three, the dimension
condition follows from Mertens' theorem, and $z\le P^{1/40}$.
With the number of primes in $I_p$ as initial mass,
multiplication by $\prod_{r\le z}r/(r-1)\ll\ell$
gives the local product \eqref{eq:series} up to $z$.
For $qt$ and for $qtp$ the remaining factors change
it by a relative $O(L/z)$, by summing $1/r$ over
divisors and $1/r^2$ elsewhere.

To estimate the remainders we use Bombieri--Vinogradov
in short intervals. In \cite[pp.~529--530, (2) and
the theorem]{PPS} take $x=2P$, $\theta=7/8$ and
$\psi=1/10$. Split into pieces of length at most
$x^{7/8}$, so that the sum of the allowed lengths
is $O(H)$. A start at $P$ follows by a right limit.
Alternatively use \cite[Theorem 1.1]{Thorner} for the
trivial extension with $\delta=1/8$ and exponent $1/20$.
One reduced residue class suffices for each squarefree
modulus supported on the active primes. Removing proper
prime powers costs $O(P^{11/20}\log^2 P)$ in all over
moduli up to $P^{1/20}$. By partial summation, the
sum of absolute errors for prime counts is
$O_A(H(\log P)^{-A})$ for any fixed $A$, also when
we use $\pi(I_p)/\ph(d)$ as main term at $d$.
Indeed include $d=1$ and use $\sum_{d\le P}1/\ph(d)
\ll\log P$. We also get $\pi(I_p)\ll H/\log P$.
The fundamental lemma now gives \eqref{eq:free}.

\subsect{Summing the errors}
At fixed $j,t,P$, intersect with the grid and the
subdivision in \eqref{eq:whole}. These cuts give
$O(L^{D_1}+L^\zeta)$ disjoint intervals $I_p$.
With $H=\max(|I_p|,P^{9/10})$ on each, we have
$\sum H\ll\sigma P$ by the choice of $C_2$. In the local
case this also uses $qtP\asymp X$ whenever there is a
term. By partial summation for $1/\log(a+qtp)$ we gain
a factor $O(1/L)$, since \eqref{eq:free} holds on all
subintervals with the same $H$.

Now $t\le 2M/P$ hits at most $3K-3$ intervals
\emph{after} $j$. Indeed each of the other three
residues occurred at most $K-1$ times before we stopped
when reading the indices in decreasing order, and $j$
was the first index seen from the winning residue.
By \eqref{eq:fmean} applied to these later intervals
as in \eqref{eq:late}, for $i=0,1$ the sum over possible
$t$ satisfies
\[
             \sum_t f(t)^i
                \ll \frac M P H_R^{3K-3}\frac{\lambda}{b}.
\]
Indeed $M/P\ge M^{3/4}$, and the product in \eqref{eq:rho}
begins at logarithm $2\lambda$ and ends at a logarithm
greater than $U/2$. If there are no later intervals
then $\lambda\gg b$. There are $O(\lambda)$ dyadic
pieces, offsetting the factor $1/\log P$ in \eqref{eq:free}.
Use $\Sa(qt)\ll_a f(q)f(t)$ and normalize by
$\ph(q)/\pi(I_0)$, taking $I_0=(0,X]$ for the global case.
The cost is at most a constant times
\[
    \frac{H_R^{3K-3}}b\sum_j\lambda_j
       \left(\exp(-c\lambda_j/(B\ell))+\ell\lambda_j^{-4}+L/z\right)
             \ll\frac{H_R^{3K-3}}{Y_R},
\]
since the $\lambda_j$ double. This proves that both
the typical discrepancy in variation and $|B_q-B'_q|$
have norm $O(H_R^{4K-4}/Y_R)$, since $3K-3\le 4K-4$
and \eqref{eq:late} covers all smaller hit counts.

\subsect{The mass revealed in full}
Every exceptional integer has a separate observation,
distinct also from the typical observations. Thus
for the exceptional part the partition with one interval
already gives the largest variation. It equals
$B_q+B'_q$ less twice the common mass on primes.
Above $XL^{-D_0}$ the latter mass is $O_a((\ell/L)B'_q)$
since $f(u)\ll\log\log(3u)$ by Mertens' theorem.
The part below the cutoff is negligible as before.
The triangle inequality in both directions proves
\eqref{eq:alllaw}.

For the lower bound in \eqref{eq:bsize} take one prime
in each of any $4K-1$ retained intervals and let $d$
be the product. We have $d\le\exp(2U)\le M^{1/32}$
by geometric spacing. Use $m=dv$ with $v$ avoiding
all the marks, $(v,a)=1$ and $2\mid v$ if $aq$ is odd.
These last conditions hold in a suitable class modulo
$2|a|$ and ensure $\Sa(qm)\gg_a f(q)$. The interval for
$v$ in this class has length $\gg_a |I_0|/(qd)$ in the
progression variable, restricting to $(X/2,X]$ in the
global case. Apply \eqref{eq:sieve} at level $M^{1/2}$
to avoid the marks. Choose $C_8$ large enough that the
relative error there is below $1/2$. The additive error
is negligible. We get $\gg_a |I_0|/(qdY_R)$ integers,
with constants also depending on the fixed parameters.
These families are disjoint since the marks of $m$
are exactly the chosen primes. The sum of $1/d$ over the
choices is $\gg_K J_0^{4K-1}$ by Mertens' theorem in
each interval. This proves \eqref{eq:bsize}. We prove
\eqref{eq:binom} after the calculation of the local
probabilities in the next section.
\end{proof}

%% file: parity.tex
\section{Parity with the small prime factors known}\label{sec:parity}

Let $\lambda$ be the Liouville function. Extend the
independent variables in \eqref{eq:local} to all primes,
putting $Y_{q,p}=0$ at $p\mid a$. For a fair sign $S$
independent of these variables, let $\gamma_{q,R}$ be
the distribution of
\begin{equation}\label{eq:signref}
   \left((Y_{q,p})_{p\le R},\
                 S,\ S\ind_{\forall p,\ Y_{q,p}<2}\right).
\end{equation}
The probability of $Y_{q,p}\ge2$ is summable over $p$.
Write $\mathcal V_R(m)=((v_p(m))_{p\le R},\lambda(m),\mu(m))$.

\begin{thm}\label{th:parity}
Fix $A,D,\eta>0$ and $0<\theta<1/2$, and let $Q\to\infty$.
Outside $O(Q(\log Q)^{-A})$ moduli $q\sim Q$ coprime
to $a$, the following holds simultaneously for all
$y,I$ in Theorem~\ref{th:windows}(2). Put $l=\log\log y$.
For all $R\ge1$ with
\[
           \log R\le
           \frac{\min(\log(y/q),(\log y)^\theta)}
                         {l^{1+\eta/2}}
\]
we have
\begin{equation}\label{eq:parity}
 \left\|\frac{\ph(q)}{\pi(I)}
          \sum_{\substack{P\in I,\ P\ {\rm prime},\ P>a\\
                           P\equiv a\bmod q}}
            \delta_{\mathcal V_R((P-a)/q)}
               -\gamma_{q,R}\right\|_1\ll l^{-\eta/4}.
\end{equation}
\end{thm}

For example, the normalized count for either nonzero
sign of $\mu((P-a)/q)$ is
\[
        \frac12\prod_{p\nmid a}
              \left(1-\frac{\ph(q)}{\ph(qp^2)}\right)
                                     +O(l^{-\eta/4}).
\]
The bound in \eqref{eq:parity} is summed over the
configurations. Conditioning on a single rare configuration
can magnify the error. For the signs of $\mu(P+2)$
over all primes see L\"u, Wang and Wu
\cite[Theorems 1 and 2]{LuWW} and Lichtman
\cite[Theorem 1.2]{Lichtman}. Hughes
\cite[Corollary 10]{Hughes} treats both functions with
a fixed shift, and also a roughness condition for an
even shift. For earlier results on parity
in the progression and twists involving the small factors
under a bilinear hypothesis see
\cite[Remark 5.2 and Theorems 5.3 and 5.7]{BBmore}.

\begin{proof}
Use dyadic scales $2y\le X<4y$, now including all
$y>Q^3$. With the notation of Section~\ref{sec:whole},
$h\ge c_0\ell^{2+\eta}$ for some fixed $c_0>0$.
This follows from the threshold when $y\le Q^3$,
and from $h\gg L$ otherwise. Take
\[
           \log R_0=4b/\ell^{1+\eta/2}.
\]
It suffices to treat $R_0$, since $R\le R_0$ and we
can project to fewer coordinates.

\subsect{Simultaneous comparison}
Use $\Rec$ with $R_0$ in place of $R$. By
\eqref{eq:rho} and Mertens' theorem, since $Y_{R_0}=\ell^{1+\eta/2}/4$
for large $X$,
\[
               \rho\ll (1+\log\ell)^{4K}\ell^{-1-\eta/2}.
\]
The exceptional masses in \eqref{eq:wholemeasure}
therefore cost $O(\ell^{-\eta/4})$ after normalization
outside $O(QL^{-A-4})$ moduli on this scale. This follows
for primes by \eqref{eq:allx} and for the model by
\eqref{eq:fmean}, with an initial piece discarded as
before. On typical quotients use \eqref{eq:gridtyp} as
in the proof of Theorem~\ref{th:windows}, taking $D_1>D+10$
to allow for the elementary bound with $L^2$. The
normalized cost with respect to $\pi(X)$ on the grid
is $\le L^{-D-5}$ outside $O(QL^{-A-4})$ moduli.
For the remaining comparison \eqref{eq:free} and the
argument following it are uniform for every modulus.
For a window of length $\sigma X$ use again
$\sum H\ll \sigma P$ in that argument, since the window
lies in $(X/4,X]$. For a prefix here $\sigma\ge1/4$
and $\sum H\ll P$ suffices. Thus dividing by $\pi(I)$
is allowed simultaneously for all these intervals.

On typical quotients the observation gives
$v_p(m)$ up to $R_0$ and $\lambda(m)=(-1)^K\lambda(w)$.
It gives $\mu(m)=(-1)^K\mu(w)$ unless a removed prime
has its square dividing $m$. There are at most
$2M\sum_{p>L^{C_2}}p^{-2}\ll M L^{-C_2}$ such integers
per modulus. Even with the bound $O_a(L)$ for each
weight, the error is negligible by the choice of $C_2$.
On exceptional quotients $m$ itself is recorded.
We have reduced the problem to \eqref{eq:series}.
The counts of exceptional moduli sum to
$O(Q(\log Q)^{-A})$ over the infinite sequence of scales.

\subsect{The two signs in the integer model}
Let $d(m)$ be the part of $m$ supported on primes
$p\le R_0$. For $g=1,\mu^2,\lambda,\mu$ use the measures
\[
       V_g(m)=\Sa(qm)g(m)\delta_{d(m)}.
\]
We multiply point masses by $\delta_u\delta_v=\delta_{uv}$,
so the norm is submultiplicative. In the variable $m$
write $V_g=g_0*D_g$ by Dirichlet convolution, where
$g_0=1$ in the first two cases and $g_0=g$ in the last
two. With $\alpha=1/\log(100R_0)$,
\begin{equation}\label{eq:dd}
       \sum_{d\ge1}\frac{\|D_g(d)\|_1}{d^{1-\alpha}}
                  \ll_a f(q)(1+\log R_0)^C
\end{equation}
for an absolute $C$.

Indeed, the local series for $D_g$ at $p$ is
\[
 \left(\sum_{j\ge0}s_p(qp^j)g(p^j)\delta_{d(p^j)}t^j\right)
      \bigg/\left(\sum_{j\ge0}g_0(p^j)t^j\right).
\]
This construction works even when the constant term
in the numerator vanishes. The denominators for
$1,\lambda,\mu$ are $1/(1-t),1/(1+t),1-t$ respectively.
Take coefficient norms at $t=p^{-1+\alpha}$.
At $p\mid q$ first extract $p/(p-1)$. The primes
dividing $2a$ cost $O_a(1)$ together. Up to $R_0$
each remaining factor is $1+O(p^{-1+\alpha})$,
which suffices since $p^\alpha\le\e$. Beyond $R_0$
the constant term is $1+O(p^{-2})$ and the coefficient
of degree one is $O(1/p)$, since $g(p)=g_0(p)$.
The higher terms contribute $O(p^{-2+2\alpha})$.
This proves absolute convergence and \eqref{eq:dd}.

Put $\gamma_g=0$ in the signed cases and
$\gamma_g=\sum_d D_g(d)/d$ in the other two. Then
\begin{align}
  \left\|\sum_{m\le u}V_g(m)-u\gamma_g\right\|_1
    &\ll_a f(q)u(1+\log R_0)^C \notag\\
    &\quad{}\times
       \big(\exp(-c\sqrt{\log u})+u^{-\alpha/2}\big)
                                \qquad(u\ge2).             \label{eq:conv}
\end{align}
For $d\le\sqrt u$ in the convolution use
$\lfloor v\rfloor=v+O(1)$ at $v=u/d$, or
$\sum_{m\le v}g_0(m)\ll v\exp(-c\sqrt{\log v})$
for the two signs by the classical zero-free region
for the Riemann zeta function (see \cite[Chapter 5]{IK}
for the classical method). The Liouville estimate
also follows from the M\"obius estimate by summing
over square divisors. Use \eqref{eq:dd} for the tail.

At each prime, weighting $(1-1/p)p^{-j}$ by $s_p(qp^j)$
gives total mass $p/(p-1)$ for $p\mid q$ and one
otherwise. The normalized probabilities are exactly
those of $Y_{q,p}$, by \eqref{eq:local}. Thus $\gamma_1/f(q)$
is the law of the exponents through $R_0$, identified
with their product of prime powers. For $\gamma_{\mu^2}/f(q)$
restrict first to the event that all exponents are
less than two and then project. These two measures
and the two zero signed measures give the law
\eqref{eq:signref}, since $\mu=\lambda\mu^2$. Indeed,
$\ind_{\lambda=1,\ \mu=1}=(\mu^2+\mu)/2$ and
$\ind_{\lambda=1,\ \mu=0}=(1-\mu^2+\lambda-\mu)/2$,
and the other two formulas follow by changing the signs.

For $u\ge M^{1/2}$ the bound in \eqref{eq:conv}
is $O_{A'}(f(q)u L^{-A'})$ for every fixed $A'$,
as $\sqrt h,\alpha h\gg\ell^{1+\eta/2}$.
For smaller endpoints use $O_a(M^{1/2}L)$.
Partial summation for $1/\log(a+qm)$ above $XL^{-D_0}$
gives a main term with factor $f(q)/q=1/\ph(q)$
times the logarithmic integral over the interval.
The omitted initial piece, the replacement of the
integral by $\pi(I)$ and the errors in \eqref{eq:conv}
cost $O(L^{-2})$ after normalization, by the prime
number theorem and by taking $D_0,A'>D+10$.
This proves \eqref{eq:parity}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:binom}]
Take $g=1$ and $R_0=\exp U$ in \eqref{eq:conv}.
If $h\ge L^{\theta+\eps}$ then $h/U\gg L^\eps$.
As in the preceding proof this gives the independent
law of the exponents in the model with error
$O_A(L^{-A})$ after normalization for every fixed $A$.
The probability of avoiding interval $j$ is
\[
  \prod_{p\in\BP_j}
        \left(1-\frac{\ph(q)}{\ph(qp)}\right)
           =\tfrac12\big(1+O_A(\lambda_j^{-A})\big)
           \qquad(A\ge1)
\]
by partial summation from the prime number theorem with
classical error term. In fact each factor differs from
$1-1/p$ by $O(1/p^2)$ even allowing $p\mid q$.
The probability of a hit has the same estimate, and
$\sum_j\lambda_j^{-A}\ll_A\ell^{-A}$. Thus every specified hit
pattern has probability $2^{-J_0}(1+O_A(\ell^{-A}))$.
Summing over patterns with fewer than $4K$ hits proves
\eqref{eq:binom}, since $2^{-J_0}\gg1/Y_R\gg L^{-1}$.
\end{proof}

%% file: weights.tex
\section{Two weights on a common range of moduli}\label{sec:weights}

We turn to the sum near $\sqrt X$. In the preceding
argument we bounded all the exceptional prime mass.
Here we will compare it to its expected value. The
comparison has a small error of one sign and a larger
error of the other sign. A signed estimate for the
ordinary prime count will allow us to use the smaller
one for the first moment.

\input{intervals}

\subsect{A comparison for primes}
Write $P(n)$ for the prime indicator in this and the
following sections. For $I\subseteq(x,2x]$ and $(j,a)=1$
put
\[
  \mathcal D_j(G;I)=\sum_{n\in I}G(n)
      \left(\ind_{n\equiv a\bmod j}
                         -\frac{\ind_{(n,j)=1}}{\ph(j)}\right).
\]
Three products enter the level of distribution question
in this section. The first is a prime. The other two
are products of three distinct primes, counted once each.
For a parameter $\delta$ put
\begin{equation}\label{eq:narrowbands}
 \begin{aligned}
   \mathcal C&=\tfrac12+[-\delta,\delta],&
   \mathcal I_4&=\tfrac14+[-3\delta/2,3\delta/2],\\
   \mathcal U&=\tfrac13+[-10\delta/3,10\delta/3],&
   \mathcal V&=\tfrac16+[-5\delta/3,5\delta/3].
 \end{aligned}
\end{equation}
Let $J_4(n)$ indicate products of three distinct primes with
two exponents $\log_x p$ in $\mathcal I_4$ and one in
$\mathcal C$. Let $J_3(n)$ indicate products of three distinct
primes with all exponents in $\mathcal U$.

\begin{prop}\label{prop:triples}
For $0<\eps<\delta\le1/4000$ fixed and $I\subseteq(x,2x]$
a common interval, we have, for every $A>0$,
\begin{equation}\label{eq:triples}
 \st_{j\le x^{1/2+\delta-\eps}}
       |\mathcal D_j(P-J_4-8J_3;I)|\ll_{a,A,\delta,\eps} x(\log x)^{-A}.
\end{equation}
\end{prop}

Consequently, a bound of the same strength for the single
nonnegative combination $J_4+8J_3$ would give it for
primes, and conversely. This leaves an open problem about
triples, with no restriction on the factorization of $j$.
The equivalent problem is in a fixed class, with an
endpoint common to the moduli. For the proof of
Theorem~\ref{th:near} we need a varying width, a comparison
of the other sign, and weights common to several scales
of the modulus.

\begin{lem}\label{lem:weights}
Fix $A>0$. Suppose $1\le R_1\le x^{0.50015}$ and write
\[
  L_x=\log x,\qquad
  \mathfrak h=\lplus(R_1/\sqrt x)+B_2\log L_x,\qquad
  \delta=\mathfrak h/L_x.
\]
For sufficiently large fixed $B_2$, there are bounded
nonnegative functions $\Mp,\Mm$ on $(x,2x]$, supported
on integers with no prime factor $\le x^{0.16}$, such that
\begin{equation}\label{eq:mass}
          \sum_n\Mp(n)\ll(x/L_x)\delta^3,
          \qquad
          \sum_n\Mm(n)\ll(x/L_x)\delta^2 .
\end{equation}
For $G=P+\Mp$ or $P-\Mm$ and every common interval
$I\subseteq(x,2x]$,
\begin{equation}\label{eq:pm}
          \st_{j\le 2R_1}|\mathcal D_j(G;I)|\ll xL_x^{-A}.
\end{equation}
In addition, for sufficiently large fixed $B_3$,
\begin{equation}\label{eq:pgood}
    \st_{\substack{j\le 2R_1\\ p\Vert j\ \text{for some prime}\\
         \exp(2\mathfrak h)L_x^{B_3}<p\le x^{0.013}}}
             |\mathcal D_j(P;I)|\ll x L_x^{-A}.
\end{equation}
Here $p\Vert j$ means $p\mid j$ and $p^2\nmid j$.
\end{lem}

\begin{proof}[Proof of Proposition~\ref{prop:triples} and Lemma~\ref{lem:weights}]
Write $F\simeq0$ for the estimate on $\mathcal D_j(F;I)$
in \eqref{eq:triples} or \eqref{eq:pm}, with the applicable
range. For \eqref{eq:pm} first restrict this notation to
the dyads $j\sim S$ with $S\ge\sqrt x L_x^{-B_0}$ for
a sufficiently large fixed $B_0$. Write $F\simeq G$ for $F-G\simeq0$. Take
\[
  (\alpha,\rho_*)=
  \begin{cases}
     (1/6-4\delta/3,\ 4/7-\delta^2)&\text{for \eqref{eq:triples}},\\
     (0.16,\ 0.57130)&\text{for \eqref{eq:pm}},
  \end{cases}
  \qquad H(n)=\ind_{n>1}\ind_{P^-(n)>x^\alpha},
\]
where $P^-$ denotes the least prime factor. In the varying
range $\delta\le0.0002$ for large $x$. We may ignore multiples
of squares of primes greater than $x^\alpha$. Each of the
$O(x^{1-\alpha})$ such integers costs $O(x^{o(1)})$ in the
two sums, by bounding the number of divisors of $n-a$ and
the harmonic sum of $1/\ph(j)$. All the multiplicities
used below are bounded since $x^{7\alpha}>2x$.

\subsect{The four regions}
Consider unordered factorizations into at most six factors
counted by $H$, with squarefree product $n\in(x,2x]$. List
their exponents in decreasing order as $t_1,\ldots,t_k$,
of sum $\Sigma=\log_x n$. A set of indices is central if
both its sum and the complementary sum belong to
$\mathcal C$. Write $N_c,N_m,N_5,N_6$ for the numbers of
factorizations at $n$ subject to the following conditions.
\begin{center}
\begin{tabular}{ccl}
\toprule
 Count & $k$ & Condition\\
\midrule
 $N_c$ & 4 & All six pairs are central.\\
 $N_m$ & 4 & $t_1+t_2>\rho_*$ and all pairs crossing
  $\{1,2\}\mid\{3,4\}$ are central.\\
 $N_5$ & 5 & All four pairs through $1$ are central.\\
 $N_6$ & 6 & All twenty triples are central.\\
\bottomrule
\end{tabular}
\end{center}
The count outside these regions is $\simeq0$, including
with any fixed number of monomial cuts on the factors
with fixed exponents. This is \cite[Proposition 8.1]{Profiles}
with the following details on uniformity.

It suffices to treat $(x,y]$, $x<y\le2x$, and take differences.
For \eqref{eq:triples} we use the fixed range of
\cite[Section 6]{Profiles}. For \eqref{eq:pm}, we use
the same $\mathfrak h$ on all dyadic intervals $j\sim S$,
$S\le R_1$. Increase the saving by two powers to cover
their sum. On the dyads just specified a noncentral
partition has a side
with product greater than $\sqrt x\exp(\mathfrak h)\ge
S L_x^{B_2}$ since $\Sigma\ge1$. This gives the margin
needed for \cite[Lemma 5.1]{Profiles}. The other tests of
Proposition 8.1 there use only the bounds on $S,\delta$
and the fixed values of $\alpha,\rho_*$. The boxes
of Section 6 there allow variable thresholds with the
same bound on their number. For smaller $S$ see below.

\input{corrections}

\subsect{The other moduli}
For \eqref{eq:pgood}, the proof of
\cite[Lemma 11.2]{Profiles} groups the remaining
factors in a central partition into two blocks. Their
scales $M',N'$ lie between $\sqrt x\exp(-\mathfrak h)$
and $\sqrt x\exp(\mathfrak h)$ up to bounded factors.
Thus $S/\min(M',N')\ll\exp(2\mathfrak h)$ and
\cite[Corollary 6.1, (6.6)]{Profiles} applies on the
indicated prime range with $B_3$ large after the losses
from subdivision.

For $S<\sqrt x L_x^{-B_0}$ apply Bombieri--Vinogradov
to $P$. The corrections themselves are covered by
\cite[Section 6, in particular (6.4)--(6.5)]{Profiles}.
In detail, omit multiples of squares of primes
$>x^{0.16}$ at cost $x^{0.84+o(1)}$ on summing over
divisors of $n-a$ and bounding the reference sum.
Each remaining term is a product of at least two
rough or prime factors with monomial restrictions.
Separate the factors by the boxes of that section,
including the additional cuts in \eqref{eq:narrowbands}.
Group them into two nonempty blocks. Both have
polynomial length and satisfy the required
Siegel--Walfisz estimates with auxiliary coprimality
conditions, as proved in that section. Its multiplicative
large sieve estimate (6.5) and the small conductor
bound give the desired saving for large $B_0$. The
number of boxes is bounded independently of $B_2$,
so this choice precedes that of $B_2$. The remaining term
$j=1$ has zero discrepancy.
\end{proof}

We will use two other estimates from the same argument.
For $\log Q\asymp\log x$ with $Q\ge x^{1/3}$,
$L_x^2\le Y_1\le x^{0.013}$,
\begin{equation}\label{eq:noprime}
    \sum_{\substack{q\sim Q\\
         \nexists\ p\ \mathrm{prime},\ Y_1<p\le x^{0.013},\ p\Vert q}}
                     \frac1{\ph(q)}
                   \ll\frac{\log Y_1}{\log x}.
\end{equation}
This is the proof of \cite[(11.2)]{Profiles}.
Multiples of $p^2$ for a prime $p>Y_1$ cost
$O((\log\log Q)/Y_1)$. For the others restrict $f(q)=q/\ph(q)$
to integers having no prime in the indicated interval,
giving a multiplicative function $f_1$. Expanding
$\log q$ by the exact prime powers dividing $q$ and
using $f_1(p^j)\le2$ and Chebyshev's bound gives
\[
  \sum_{q\sim Q} f_1(q)\log q
       \le \sum_{m\le2Q}f_1(m)\sum_{p^j\le2Q/m}2j\log p
       \ll Q\sum_{m\le2Q} f_1(m)/m\ll Q\log Y_1,
\]
by the Euler product and Mertens' theorem.

The signed estimate, for every fixed $A>0$, is
\begin{equation}\label{eq:signed}
              \st_{q\le D}d_q(X)\ll_{a,A} X L^{-A}
                     \qquad(1\le D\le X^{0.6}).
\end{equation}
See \cite[Theorem 6.2 and the following remark]{Drap}
with $a_1=a,a_2=1$, and \cite[(11.3)]{Profiles} for
the deduction including partial summation. A possible
exceptional conductor $f_0$ in that estimate contributes
$O(XL^2/\ph(f_0))$ by summing on multiples of $f_0$.
For $f_0$ below a sufficiently large power of $L$ one
uses Siegel--Walfisz instead. We need \eqref{eq:signed}
only for the ordinary count at $X$, even when estimating
variation with observations.

\begin{proof}[Proof of Theorem~\ref{th:quartic}]
Put $z_q=\ph(q)d_q(X)/\pi(X)$. Split $(0,X]$ into dyadic
blocks $(x,2x]$ down to $XL^{-D}$, with $D>10s+20$.
The initial piece, of length $O(XL^{-D})$, costs
$O(L^{1-D})$ per modulus after normalization by the
trivial progression count. For $Q\le X^{1/3}$,
Bombieri--Vinogradov suffices directly for the first
moment, and $|z_q|\ll1$ by Brun--Titchmarsh
\cite[Theorem 4.2]{Sieve} then covers all $s$.

For larger $Q$ take $R_1=Q$ in Lemma~\ref{lem:weights}
on each block, with saving $A>2D$. We have
$\delta\ll w$, and every prime in a block is coprime to
$q\le2Q$. Call a modulus good for the block if it is in
the range of \eqref{eq:pgood}. The other moduli have
mass $O(w)$ under $1/\ph(q)$ by \eqref{eq:noprime} with
$Y_1=\exp(2\mathfrak h)L_x^{B_3}$. Off the good set the
positive part of the block discrepancy is at most
\[
  |\mathcal D_q(P+\Mp;(x,2x])|
             +\frac1{\ph(q)}\sum_{x<n\le2x}\Mp(n).
\]
The negative part has the same bound with $P-\Mm$ and
$\Mm$. On the good set use \eqref{eq:pgood} for both signs.
Summing the positive bound and using \eqref{eq:mass} gives
\[
    \st_{q\sim Q}\frac{\max(z_q,0)}{\ph(q)}
       \ll L^{1-D}+\sum_x (x/X) w^3 w \ll w^4.
\]
By \eqref{eq:signed} and $|t|=2\max(t,0)-t$ the same holds
for $|z_q|$. On each modulus the two bounds give
\[
 \max(z_q,0)\ll w^3+b_q,\qquad
 |z_q|\ll w^2+b_q,\qquad
 b_q\ge0,\quad\st_{q\sim Q} b_q/\ph(q)\ll L^{1-D}.
\]
The set $b_q>L^{-4}$ has mass $O(L^{5-D})$ and there we
use $|z_q|\ll1$ again. On the other moduli multiply the
two first moment bounds by $O_s(w^{3(s-1)})$ and
$O_s(w^{2(s-1)})$, respectively.
\end{proof}

%% file: intervals.tex
\subsect{Two intervals and a coefficient}
We need a numerical version of the argument of Huixi Li
\cite[Section 2.6]{Huixi}. His Corollary 1.2 has a more
general domain and gives a saving at each modulus, with a
different choice of exponents. We average over moduli
and work throughout with sharp intervals. This allows us
to use only the cubefree case of his Theorem 1.1.

\begin{lem}\label{lem:two}
Let $A,B,Y\ge1$, $ABY\asymp x$ and $Y\ll x^{0.45}$.
For intervals $I\subseteq(A,2A]$, $J\subseteq(B,2B]$ and
complex coefficients $|\beta_y|\ll\tau(y)^c$ supported
on positive integers $y\le cY$, with $c$ fixed, we have
\begin{equation}\label{eq:two}
 \sum_{q\le x^{0.50025}}\max_{(b,q)=1}
 \abs{\sum_y\beta_y\sum_{m\in I,\ n\in J}
  \left(\ind_{ymn\equiv b\bmod q}
          -\frac{\ind_{(ymn,q)=1}}{\ph(q)}\right)}
   \ll x^{1-0.00008}.
\end{equation}
The intervals and coefficients may depend on $q$.
\end{lem}

\begin{proof}
Put $q_3=\prod_{p^e\Vert q,\ e\ge3}p^e$. The contribution of a
single $q$ is $O(x^{1+o(1)}/q)$ by bounding the weighted
multiplicity of each product by $x^{o(1)}$. There are
$O(D^{1/3})$ possible values of $q_3$ up to $D$, since each is
of the form $u^3v^4w^5$ and $\sum v^{-4/3}w^{-5/3}$ converges.
Thus $q_3>x^{0.0002}$ costs at most
$x^{1-(2/3)0.0002+o(1)}$ on summing reciprocals. We may
suppose $q_3\le x^{0.0002}$ and $q\ge2$.

Write $\e_r(s)=\exp(2\pi i s/r)$ and
\[
  S_r(z)=\sum_{v\in(\ZZ/r\ZZ)^\times}\e_r(v+z/v),\qquad
  K_{r,b}(z,y)=r^{-1}S_r(bz/y) \quad ((y,r)=1).
\]
Set nonunit columns to zero. This matrix is a contraction
for counting measure. Indeed, substituting $t=b/(yv)$ in
the sum gives phases $zt+bt^{-1}y^{-1}$. These give two
normalized Fourier transforms with restrictions to units
and permutations of the unit coordinates.

Restrict to $(y,q)=1$ and complete both intervals by
finite Fourier inversion with frequencies $h,k$ in
$(-q/2,q/2]$. Subtract the average over the unit classes
$b$. Terms with $hk=0$ disappear since they are independent
of $b$. For the others use Selberg's identity \cite[(2)]{HK}
\[
  \sum_{v\in(\ZZ/q\ZZ)^\times}\e_q(hv+bk/(yv))
    =\sum_{d\mid(h,k,q)}d S_{q/d}\big(b(h/d)(k/d)/y\big).
\]
Fix $d$ and put $r=q/d$, $h'=h/d$, $k'=k/d$. Then $r\ge2$.
For $H_i\ge1$ restrict to $H_1\le |h'|<2H_1$,
$H_2\le |k'|<2H_2$, and put
\[
 W=\max(1,AH_1/r)\max(1,BH_2/r),\qquad
 M=H_1H_2\le Wr^2/(AB).
\]
The product of the interval transforms, divided by $AB$,
is $O(1/W)$ by the geometric sum bound. Group by the integer
$z=h'k'$, then reduce modulo $r$. Each integer has
$x^{o(1)}$ representations, and each residue contains
$O(1+M/r)$ such integers. Thus the Euclidean norm of the
resulting sequence is
\[
 \ll x^{o(1)}\frac{\sqrt M}{W}\sqrt{1+M/r}
 \ll x^{o(1)}\frac r{\sqrt{AB}}
                    \left(W^{-1/2}+\sqrt{r/(AB)}\right).
\]
The sequence on $y$ has norm $\ll x^{o(1)}\sqrt{Y(1+Y/r)}$
after reduction. If $G$ bounds the norm of $K_{r,b}$ on
these supports uniformly in $b$, the factor before the
bilinear form is $ABdr/q^2=AB/q$. Dividing by $x/q$, we
obtain, including the average over $b$, a bound
\begin{equation}\label{eq:bilin}
    \ll x^{o(1)}\frac r{\sqrt x}\sqrt{1+Y/r}
                   \left(W^{-1/2}+\sqrt{r/(AB)}\right) G.
\end{equation}

The contraction suffices for $r\le x^{0.499}$, since
$r^2+rY\ll x^{0.998}$ and $AB\gg x^{0.55}$. For larger $r$
it suffices also when $W>x^{0.001}$. The first factor
apart from $x^{o(1)}$ then costs at most $O(x^{0.00025})$
and the two terms in parentheses save $x^{0.0005}$ and
$x^{0.024875}$ respectively.

In the remaining case write $r=r_0r_1$ where $r_1$ is the
product of the exact prime powers of exponent at least
three in $r$. Thus $r_1\mid q_3$ and $r_0\ge x^{0.4988}$
is cubefree. The supports lie in the images of
$[-4M,4M]$ and $[1,cY]$ with $M\ll x^{0.4515}$. Both
lengths are at most $r_0^{0.91}$ for large $x$.
By the Chinese remainder theorem the matrix is a tensor
product of the matrices modulo $r_0,r_1$ with multipliers
$b/r_1^2,b/r_0^2$, respectively. Enlarge the supports to
the full inverse images of their projections modulo $r_0$.
Use contraction at $r_1$ (or omit this factor if $r_1=1$)
and \cite[Theorem 1.1]{Huixi} with $\eta=0.09$ at $r_0$.
The theorem allows all numerator residues. Hence
\[
         G\ll r_0^{-0.09^2/12}\le x^{-0.00033669}.
\]
This makes \eqref{eq:bilin} at most $x^{-0.00008669+o(1)}$.
The sums over $d\mid q$, the frequency intervals and the
harmonic sum over $q$ are absorbed by the margin.
\end{proof}

%% file: corrections.tex
\subsect{Removing the mixed region}
We claim that $N_m\simeq0$, also with the extra cuts.
Use the boxes just cited. The discrepancy on boxes meeting
a boundary is negligible by \cite[(6.4)]{Profiles}. Lower
the sifting limit of the two largest factors to
$z_0=\exp(L_x/(\log L_x)^3)$ as in Section 6 there. For each
change the difference is handled by isolating the least
prime and combining all remaining variables into the
long coefficient. This gives a negligible discrepancy.
We dropped the squarefree condition at negligible cost
before lowering the sifting limit. We therefore apply
the interval estimates without any squarefree restriction.

Expand only the two indicators with the lower sifting
limit, by inclusion-exclusion up to $d_i\le x^\kappa$.
Take $\kappa=10^{-6}$ in the varying range and
$\kappa=\min(10^{-6},\eps/10)$ in the fixed range.
The first paragraph of the proof of \cite[Lemma 7.1]{Profiles}
applies with this fixed $\kappa$. The discarded reciprocal
sum per variable is
$\ll \exp(-\kappa(\log L_x)^3)L_x^{O(1)}$, which suffices
for the tuple count and the divisor moment in (6.4) there.

Divide the two intervals by $d_1,d_2$. Combine the other
two factors into one coefficient bounded by $\tau(y)$ at
their product $y$. Its length is $\ll x^{1-\rho_*}$.
The product of the three scales is comparable with
$x'=x/(d_1d_2)$. We have
\[
  x^{1-\rho_*}\ll (x')^{0.45},\qquad
  j\le (x')^{0.50025}
\]
in both ranges, for large $x$. If $(j,d_1d_2)>1$ both
parts of the discrepancy vanish. Otherwise use
Lemma~\ref{lem:two} at $x'$ with class $a/(d_1d_2)$
modulo $j$. For $\xi=0.00008$ we have
$(x')^{1-\xi}\le x^{1-(1-2\kappa)\xi}/(d_1d_2)$.
This leaves a power saving after summing the divisors
and boxes, proving the claim.

\subsect{Two identities with triples}
In $N_c$ all four exponents belong to $\mathcal I_4$,
since the three pair sums through $t_i$ belong to
$[\Sigma-1/2-\delta,1/2+\delta]$ and add to $\Sigma+2t_i$.
In $N_5$ the four pair sums through $t_1$ add to
$\Sigma+3t_1$, giving $|t_1-1/3|\le4\delta/3$. The
four others differ pairwise by at most $2\delta$, and
any three have central sum. This puts each in $\mathcal V$,
since it differs from the mean of such a triple by at most
$4\delta/3$. In $N_6$ the same argument applies to every
factor, by comparing triples sharing two indices.

On $n\le2x$ the convolution logarithm of $\ind_{\{1\}}+H$
is $\sum_{k=1}^6(-1)^{k-1}H^{*k}/k$. By the Euler product
it detects prime powers $p^i$ with $p>x^\alpha$, assigning
them weight $1/i$. Insert this identity on each prime,
keeping all size cuts and ignoring multiples of the
large squares. As in \cite[Section 3, Lemma 3.1]{Transfers},
a group of $r$ factors contributes $(-1)^{r-1}(r-1)!$,
by counting its orders in the logarithm. Equal size
conditions on distinct primes are treated without order.
After removing the mixed region we get
\begin{equation}\label{eq:reduced}
 \begin{aligned}
 P&\simeq -6N_c+24N_5-120N_6,\\
 J_4&\simeq -6N_c,\qquad J_3\simeq3N_5-15N_6 .
 \end{aligned}
\end{equation}
Indeed, in $N_c$ there are six choices of the pair in
$\mathcal C$ and its two singletons for $J_4$. There
is no group in $\mathcal U$. In $N_5,N_6$ no group has
exponent in $\mathcal I_4$. To form $J_3$ in $N_5$ take
the largest factor and partition the four others into
two pairs in three ways. In $N_6$ take three pairs in
fifteen ways. These pairs all have exponents in $\mathcal U$
by \eqref{eq:narrowbands}, and the same bounds exclude every
other choice. This proves \eqref{eq:reduced}, hence
\eqref{eq:triples}. The comparison is one of discrepancies.
For instance $J_4$ vanishes on a product of four distinct
primes counted by $N_c$. The model of \cite{Transfers} does
not include the new estimate for the mixed region.

\subsect{A positive correction}
Let $N_m^\circ$ count just the factorizations in $N_m$
with $t_1,t_2\in\mathcal U$ and $t_3,t_4\in\mathcal V$.
Put
\begin{equation}\label{eq:narrow}
     \Mp=6N_c+6N_m^\circ-24N_5+120N_6,\qquad
     \Mm=J_4+8J_3 .
\end{equation}
Since $N_m^\circ\simeq0$, we have \eqref{eq:pm}.
We retained part of the mixed region for the sign of
$\Mp$. We verify that all the compensating terms in
the proof of \cite[Proposition 10.1]{Profiles} have
survived the restriction to $N_m^\circ$.

Only $N_5>0$ needs checking. In each such factorization
merge any two of the four smaller factors. Their product
has exponent in $\mathcal U$, as does the largest factor.
Their two exponents sum to at least $2/3-14\delta/3>\rho_*$.
The other two exponents are in $\mathcal V$, and all
four crossing pairs are central, directly or by taking
complements. With five primes this gives six different
factorizations counted by $N_m^\circ$, so $\Mp\ge36-24$.

With six primes, each term of $N_5$ has one pair and
four singletons. The pair has the largest exponent since
$2\alpha>\Sigma-5\alpha$. Such a pair contributes precisely
when all four triples through it are central. Call these
pairs admissible and let $b$ be their number. Each gives
the six merges above. A repetition requires that both
disjoint pairs be admissible. If every triple is central,
$b=15$ and there are at least $45$ different merges,
so $\Mp\ge270-360+120=30$. Otherwise fix a failed
partition into triples. Each admissible pair joins its
two sides. At most four pairs disjoint from an admissible
pair can then be admissible. Thus there are at least
$6b-4b/2=4b$ different merges, giving $\Mp\ge0$ again.

The support conditions are immediate. For \eqref{eq:mass}
keep only the positive terms. In a product of $k$ factors
of the indicated sizes there are $O((\delta L_x)^{k-1})$
choices of dyadic intervals, since the last scale is
fixed up to bounded factors. On each interval of scale
$D$ the count of rough factors is $\ll D/L_x$ by the
argument of \cite[Lemma 11.1]{Profiles}. Thus the mass
is $\ll(x/L_x)\delta^{k-1}$, with $k\ge4$ in $\Mp$ and
$k=3$ in $\Mm$.

%% file: transfer.tex
\section{Testing a weight on the quotient}\label{sec:transfer}

If $\mathcal D_j(G;I)$ is small in sum for enough $j$,
we can insert an arbitrary test of all small prime powers
in the quotient. A key point is that the magnitude of
$G$ alone suffices for the truncation.

\begin{lem}\label{lem:transfer}
Fix $A>0$ and $0<\gamma'<1$. There are constants
$C_4,A_3>0$ with the following property.
Let $1\le U_0\le L_x^{1-\gamma'}$,
$D=\exp(C_4 U_0\log L_x)$, $1\le Q$, $QD\le x^{0.55}$,
and let $\mathcal P$ be any set of primes up to
$\exp U_0$ not dividing $a$. Denote by $[m]$ the vector
of valuations of $m$ at these primes, and by $Y_q$ the
corresponding vector in \eqref{eq:local}.

Let $G$ be bounded and supported in $(x,2x]$ on integers
with no prime factor in $\mathcal P$. Let $\mathcal Q$
be any subset of the moduli $q\sim Q$ coprime to $a$.
For a common interval $I\subseteq(x,2x]$ suppose
\begin{equation}\label{eq:dass}
    \sum_{j\in\mathcal J}|\mathcal D_j(G;I)|
       \ll x L_x^{-A_3},\qquad
    \mathcal J=\{qd:q\in\mathcal Q,\ d\le D,\
                   p\mid d\Rightarrow p\in\mathcal P\}.
\end{equation}
For arbitrary functions $|F_q|\le1$ of the valuation
vector, we have
\begin{equation}\label{eq:trans}
 \sum_{q\in\mathcal Q}\left|
      \sum_{\substack{n\in I\\n\equiv a\bmod q}}
         G(n) F_q([(n-a)/q])
      -\frac{\E F_q(Y_q)}{\ph(q)}
                   \sum_{\substack{n\in I\\(n,q)=1}}G(n)\right|
                                      \ll x L_x^{-A}.
\end{equation}
The same holds for $\mathcal Q=\{1\}$ with $Q=1$.
\end{lem}

\begin{proof}
In this proof the divisors $d$ are supported on
$\mathcal P$. By M\"obius inversion on the part of $m$
supported on these primes,
\[
   F_q([m])=\sum_{d\mid m}c_q(d),\qquad
   c_q(d)=\sum_{b\mid d}\mu(d/b) F_q([b]),\qquad
                       |c_q(d)|\le\tau(d).
\]
In the model apply this to $m=\prod_{p\in\mathcal P}p^{Y_{q,p}}$.
By independence the probability of $d\mid m$ is
$\ph(q)/\ph(qd)$, including when $q,d$ have a common
factor. For example, for $p\mid q$, testing $p^2\mid m$
requires the modulus $qp^2$ and has model probability
$1/p^2$. The test is not determined by the exponent
of $p$ in $q$.

On the integer side, a term with $d\mid(n-a)/q$ requires
$qd\le 3x$, so its class contains $O(x/(qd))$ integers
of $I$. On the model side use
$\ph(qd)\ge\ph(q)\ph(d)$. Summing first in $q$, the
total cost of $d>D$ on both sides is
\begin{align*}
    &\ll x\sum_{d>D}\frac{\tau(d)}{\ph(d)}
     \le x D^{-\sigma}
             \prod_{p\le \exp U_0}(1-p^{\sigma-1})^{-4}
       \ll x L_x^{-C_4/4+O(1)},\qquad
                         \sigma=1/(4U_0).
\end{align*}
Indeed $\tau(d)d/\ph(d)\le\tau(d)^2\le\tau_4(d)$,
and $p^\sigma\le\exp(1/4)$ for the primes in the
product. Mertens' estimate proves the last bound.
This justifies absolute summation and the choice of
$C_4$.

For $d\le D$ we may insert $(n,d)=1$ in the reference
sum by the support of $G$. The remaining cost is bounded
by
\[
  \sum_{j\in\mathcal J}\tau(j)^2|\mathcal D_j(G;I)|,
\]
since $j=qd$ has at most $\tau(j)$ representations.
Use Cauchy's inequality with \eqref{eq:dass} and
$|\mathcal D_j(G;I)|\ll x/\ph(j)$ to bound this by
\[
    \ll x L_x^{-A_3/2}
           \left(\sum_{j\le x}\frac{\tau(j)^5}{j}\right)^{1/2}
         \ll x L_x^{16-A_3/2}.
\]
Here $\tau^5\le\tau_{32}$. Thus $A_3>2A+34$ suffices.
\end{proof}

All estimates in the lemma are independent of the
choice of tests. For example, the indicator of being
exceptional times the indicator of any union of
observation cells is a single permissible test when
$\mathcal P$ contains both the marks and the primes
in the observation. The set of cells can vary with $q$.

%% file: signs.tex
\section{The cost of the exceptional observations}\label{sec:signs}

\begin{proof}[Proof of Theorem~\ref{th:near}]
Keep the notation of \eqref{eq:nearpar}. We prove the
estimate for $\OO^\sharp$, hence also for $\OO$. Use the grid
of \eqref{eq:grid} with $F>10s+20$. Refine it at
$X/2^i$, $i=1,\ldots,i_0$, where $i_0$ is maximal with
$X/2^{i_0}\ge XL^{-D_0}$, $D_0>F+3$. By the two positive
masses, the first part up to $X/2^{i_0}$ costs $O(L^{-F})$
in the normalized sum. On the other cells we work with
$I\subseteq(x,2x]$ where $x=X/2^i$. We will bound the
two full grid sums in \eqref{eq:grid}, including the
first part. Thus the signed total at the end will be
exactly $d_q(X)$.

Choose $0<\theta<1/2$ with $1/2-\theta<\eps/(4s)$ and put
\[
        U=\min(t/\ell,L^\theta/2),\qquad
        U_0=\max(1,\log Z,U).
\]
Choose the parameters in \eqref{eq:typmeas} and
\eqref{eq:modelp} to give a saving of $L^{-A}$ against
$X$ for each cell in summed unnormalized error, where
$A>D_1+F+6$. In the latter estimate include all marks,
using $W=\max(Z,\exp U,z)$. Indeed $M\ge X^{1/3}$ and
$\log W\le L^{1-\gamma'}$ for $\gamma'$ sufficiently
small in terms of $\gamma$. The typical reference measure
is the restriction of the extended model to typical
quotients, projected onto the observation. The actual
typical measure differs from it, with the factor
$\pi(I)/\ph(q)$ included in the reference, by a negligible
sum of norms by these two estimates. By \eqref{eq:u},
\begin{equation}\label{eq:prob}
       u_q\ll \rho\ll L^{\eps/(2s)}R .
\end{equation}
In fact $U\le b$, $b/U\le 2\ell L^{1/2-\theta}$ and
$1+J_0\ll\ell$. The fixed powers of $\ell$ can be absorbed
after $K$ has been chosen.

\subsect{Which moduli need the corrections?}
Apply Lemma~\ref{lem:transfer} with saving $A$ and with
$\mathcal P$ the union of the marks and the primes of the
observation. Take $\gamma'$ small enough to cover $U_0$
with $L_x$ in place of $L$. In each block $(x,2x]$ use
the same $D$ throughout. We have
\[
      \log D\ll t,\qquad \log D=o(L),\qquad
                R_1=QD\le x^{0.50015}
\]
for large $X$ since $Q\le X^{0.5001}$. If
\begin{equation}\label{eq:classical}
      Q\le\sq\exp(-C_5(1+\log Z)\ell)
\end{equation}
for a sufficiently large fixed $C_5$, then $v=0$ and
$U_0\le 1+\log Z$. Bombieri--Vinogradov supplies
\eqref{eq:dass} for $P$ up to $2QD$, by the choice of
$C_5$ after $C_4,A_3,D_0$. Lemma~\ref{lem:transfer}
for $P$ gives the comparison directly for all observations,
since $(n,q)=1$ on primes in $I$. This argument works
also for $q=1$. The sum of the normalized grid errors
with measure $1/\ph(q)$ is $O(L^{-F})$ here.

Above \eqref{eq:classical}, $\log Q\sim L/2$ if $v=o(L)$,
and in all cases $\log Q\asymp L$ and $Q\ge x^{1/3}$.
Use Lemma~\ref{lem:weights} with saving $A_3$ and
$R_1=QD$. We have $\mathfrak h\ll t$, $\delta\ll w_0$.
Call a modulus in this block good if $p\Vert q$ for
some prime
\[
   Y_1=\max(\exp U_0,\exp(2\mathfrak h)L_x^{B_3})<p\le x^{0.013}.
\]
The lower threshold is below the upper one for large
$X$ since $\mathfrak h\le0.0002 L_x$ and $U_0=o(L)$.
Every $j=qd$ in Lemma~\ref{lem:transfer} has $p\Vert j$
for this same prime. Hence \eqref{eq:pgood} supplies
\eqref{eq:dass} for $P$ on the good moduli. Also
\begin{equation}\label{eq:bad}
        \sum_{\substack{q\sim Q\\ q\ \mathrm{not\ good}}}
                            \frac1{\ph(q)}\ll w_0
\end{equation}
by \eqref{eq:noprime}, since $\log Y_1\ll t$.
On all moduli we may use the two weights of
\eqref{eq:pm} in Lemma~\ref{lem:transfer}, since the
primes in $\mathcal P$ are at most $x^{o(1)}$.
The weights are common to all cells of the block.

\subsect{The two signs on one cell}
Let $e_{q,\exc}(I)$ denote the difference of the exceptional
parts of the two measures in \eqref{eq:measure}. The
reference is again defined by extending the model,
restricting and projecting. Let $B_q$ be the set of
observations with positive difference, and use the test
$F_q$ of membership in $B_q$ and exceptionality. Its
expectation is at most $u_q$. With $G=P+\Mp$ in
\eqref{eq:trans} we get
\begin{equation}\label{eq:onepos}
    \|e_{q,\exc}(I)\|_+
           \le b_{q,I}+
             \frac{u_q}{\ph(q)}\sum_{n\in I}\Mp(n),
       \qquad
           \st_{q\sim Q} b_{q,I}\ll x L_x^{-A},
\end{equation}
where $b_{q,I}$ is the absolute error of the transfer.
Indeed, subtracting the prime reference leaves the
reference of the correction, and its actual sum is
nonnegative and enters with a minus sign. For the
negative difference use its own set of observations
and $G=P-\Mm$. This gives the same estimate for
$\|-e_{q,\exc}(I)\|_+$ with $\Mm$ in place of $\Mp$.
We use these two transfers on the moduli which are
not good. On good moduli take $G=P$ and the sign as
test, omitting both correction terms. We may include
this third transfer error in $b_{q,I}$.

For example, take $a=1$, $Z\ge2$ and $2\in E$.
For even $q$, the event that the quotient is odd and
exceptional has model probability $u_q/2$, by independence
since $2$ is not a mark. Testing this event in the
upper comparison costs at most
$u_q\sum_{n\in I}\Mp(n)/(2\ph(q))$ from the correction.
This uses no information about how often the correction
itself has an odd exceptional quotient.

\subsect{The first moment}
Write $S_q^+,S_q^1$ for the grid sums on the right of
\eqref{eq:grid}, without the error terms. Sum
\eqref{eq:onepos} on the cells in a block and apply
\eqref{eq:mass}. For the first moment with weight
$1/\ph(q)$ after normalization, the correction costs
\[
       \ll \frac{x}{X}\rho w_0^3
               \sum_{\substack{q\sim Q\\q\ \mathrm{not\ good}}}
                   \frac1{\ph(q)}
           \ll \frac{x}{X}\rho w_0^4.
\]
Thus, adding the typical errors, the transfer errors
and the initial piece, we obtain
\begin{equation}\label{eq:firstpos}
          \st_{q\sim Q}\frac{S_q^+}{\ph(q)}
                     \ll \rho w_0^4+L^{-F}.
\end{equation}
The geometric sum of $x/X$ is bounded even if the good
set changes from block to block. For the full norm use
the identity
\[
               S_q^1=2 S_q^+-\frac{\ph(q)}{\pi(X)}d_q(X).
\]
It follows from $|u|=2\max(u,0)-u$ on every observation
cell, since their signed total on the whole grid is
$d_q(X)$. By \eqref{eq:signed} at $Q$ and $2Q$, the
estimate \eqref{eq:firstpos} holds for $S_q^1$ as well.
This use of the signed sum precedes the passage to
variation of order $r$.

\subsect{Higher moments}
Using \eqref{eq:mass} on each modulus with both signs
gives
\[
      S_q^+\ll \rho w_0^3+b_q,\qquad
      S_q^1\ll \rho w_0^2+b_q,\qquad
      b_q\ge0,\quad\st_{q\sim Q}\frac{b_q}{\ph(q)}\ll L^{-F}.
\]
Here $b_q$ collects all normalized errors and the initial
piece. We have $w_0\ge1/L$ and $\rho\gg 1/L$ by Mertens'
theorem. The moduli with $b_q>L^{-5}$ have mass
$O(L^{5-F})$. On them $S_q^1\ll1$ by Brun--Titchmarsh
\cite[Theorem 4.2]{Sieve} applied on the whole interval.
Elsewhere multiply the two first moment bounds by
$O_s((\rho w_0^3)^{s-1})$ and $O_s((\rho w_0^2)^{s-1})$,
respectively. This gives
\[
    \st_{q\sim Q}\frac{(S_q^1)^s}{\ph(q)}
       \ll \rho^s w_0^{2s+2},\qquad
    \st_{q\sim Q}\frac{(S_q^+)^s}{\ph(q)}
       \ll \rho^s w_0^{3s+1}.
\]
Now \eqref{eq:grid} and \eqref{eq:prob} give
\eqref{eq:near}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:total}]
Take $s=1$ and choose one set of marks using
$U=\min(T/\ell,L^\theta/2)$. In the preceding proof we
can increase $t$ to $T$ on every modulus interval, using
$w_0=T/L$, $b=\min(T,\sqrt L)$ in the bounds. Use
the classical cutoff
\[
  \sq\exp\left(-C_5(1+\log Z+U)\ell\right).
\]
Since $\log D\ll (1+\log Z+U)\ell$, this suffices for
Bombieri--Vinogradov, including $q=1$. The exponent
in the exponential is $O(T)$ and $o(L)$, so $Q\ge x^{1/3}$
above this cutoff in every case. The bounds $\mathfrak h\ll T$,
$\log Y_1\ll T$ follow as before. The estimate
\eqref{eq:prob} now uses this common $b$.

The small dyadic intervals cost $O(L^{1-F})$ in total.
There are $O(T)$ remaining dyadic intervals up to
$\sq\exp V$. The bound for each of them uses
\[
     T^4 R
      \le\min\left(T^4, H_E(\sqrt L) T^3
                              (1+T/\sqrt L)\right).
\]
To cover all integers start at the upper limit and halve,
covering the last bounded set of moduli with $q=1$ and
$1<q\le2$. Thus \eqref{eq:near} with the indicated
changes gives \eqref{eq:joint}, completing also the proof
of Theorem~\ref{th:deletion}. Taking $Z=1$ and using
$D_q(X)\le T_q$ proves Theorem~\ref{th:sum}.
\end{proof}

%% file: references.tex
\subsect{Acknowledgement}
I thank Runbo Li for drawing my attention to the distribution
of products of primes in a fixed residue class beyond the
square root for unrestricted moduli.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{QuotientLaw.lean}
checks selected arithmetic identities, sign inequalities,
exponent calculations and the inversion for the two signs. The script \texttt{patterns.py}
tests the local laws and the removal of selected primes
on finite examples. It includes the averaging in one
prime in Section~\ref{sec:whole} and the sign check on
six primes in Section~\ref{sec:weights}. Neither check establishes the analytic
estimates. The proofs are proposed arguments. No part is
claimed to have been verified and understood by a human.

\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup